\documentclass[aps,prapplied,twocolumn,superscriptaddress,longbibliography,floatfix]{revtex4-2}

\usepackage{amsmath,amssymb,amsfonts}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{dcolumn}
\usepackage{bm}
\usepackage{hyperref}
\usepackage{xcolor}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newcommand{\ket}[1]{\lvert #1 \rangle}
\newcommand{\bra}[1]{\langle #1 \rvert}

\newcommand{\Fghz}{F_{\mathrm{GHZ}}}
\newcommand{\Fbell}{F_{\mathrm{Bell}}}

\begin{document}

\title{Dwell-aware GHZ memory compression and gate-level compensation of preparation-conditioned Bell phase on a superconducting processor}

\author{Robert Kadlec}
\email{kadlecr@mail.muni.cz}
\thanks{ORCID: \href{https://orcid.org/0009-0003-9245-8130}{0009-0003-9245-8130}}
\affiliation{Masaryk University, Brno, Czech Republic}

\date{December 16, 2026}

\begin{abstract}
Routing entangling gates across a planar superconducting processor forces idle entangled subregisters to dwell alongside active pulses and shared wires. Across $82$ primary jobs ($1\,343\,488$ raw shots, plus two ancillary Stage-0 characterization jobs) on the nine-qubit tunable-coupler processor QuTech \texttt{Tuna-9}, we combine dwell-aware memory compression with gate-level bridge phase metrology, virtual-$Z$ compensation, and target-state diagnostic controls. First, folding a known three-qubit Greenberger--Horne--Zeilinger (GHZ) target onto an echoed anchor qubit ($q_6$) while routing a remote Bell pair $(q_0,q_5)$ across shared wire $q_2$ via a four-$\mathrm{CNOT}$ bridge yielded positive paired GHZ witness contrasts in all $20$ time-interleaved jobs, lifting raw five-context GHZ fidelity estimates by $+7.79\;\mathrm{pp}$ at $1.24\;\mu\mathrm{s}$ (exploratory between-job $95\%$ interval $[+3.90,+11.69]\;\mathrm{pp}$) and $+11.54\;\mathrm{pp}$ at $2.04\;\mu\mathrm{s}$ ($[+9.22,+13.85]\;\mathrm{pp}$), while transparently recording failed unconditioned pooled Bell criteria during chronological real-correlator sign reversals. Second, identical-working-gate in-shot metrology resolves a $-12.33^\circ$ [$95\%$ shot CI: $-13.45^\circ,-11.21^\circ$] preparation-conditioned Bell phase contrast between nominal bridge-entry states $\ket{000}$ and $\ket{111}$, with single-qubit interventions identifying bridge wire $q_2$ ($-9.38^\circ$) as the strongest diagnostic control while $q_4, q_6$ contrasts are unresolved. Third, after verifying sub-degree virtual-$R_z$ command discrimination on two qubits ($q_2$ and $q_4$), a frozen virtual-$R_z$ correction ($\theta_{\mathrm{lock}} = -5.386^\circ$) calibrated at one bridge reduced the preparation-conditioned Bell phase contrast by $90.7\%$ ($-11.17^\circ \to -1.04^\circ$) and $81.9\%$ ($-11.40^\circ \to -2.06^\circ$) in two subsequent counterbalanced blocks ($+7.2$--$7.9\;\mathrm{h}$ and $+12.7$--$13.5\;\mathrm{h}$ post-calibration; pooled relative coherence change $-0.53\% \pm 0.30\%$ [$-1.11\%,+0.06\%$]). Fourth, same-epoch target-state comparisons ($q_5 = \ket{0}$ vs $\ket{+}$) resolved a $-31.45^\circ$ splitting at $4\times$ depth ($16$ $\mathrm{CZ}$), where applying the frozen $1\times$ trim once per bridge without depth-specific retuning reduced the $q_5 = \ket{0}$ contrast in that window from $-40.44^\circ$ to $+0.87^\circ$ [$-0.94^\circ,+2.69^\circ$], lifting the phase-optimized equatorial fidelity estimate of the reduced $q_0$ mixture by $+1.57\;\mathrm{pp}$ [$+1.06,+2.07$] ($\Delta\lvert C\rvert = +0.0040$). Fifth, at four bridges, same-shot measurements across all four target preparations $q_5 \in \{\ket{0},\ket{1},\ket{+},\ket{-}\}$ reject both a pure $\mathrm{CZ}(2,5)$ conditional-phase model ($D_1 - D_0 = +23.44^\circ$) and a pure inter-gate local-$R_{z,5}$ model ($D_- - D_+ = -41.08^\circ$), defining effective contrast coefficients of $-5.14^\circ/\mathrm{CZ}$ and $-2.93^\circ/\mathrm{bridge}$; a separate matched-$360\;\mathrm{ns}$ cross-Ramsey experiment on edge $(2,5)$ exhibits a pulse-count-dependent conditional phase of comparable scale ($-3.49^\circ$ to $-4.95^\circ/\mathrm{CZ}$), and direct $q_5$ $Z$-readout reveals a $+15.59\;\mathrm{pp}$ difference between bridge preparations ($23.70\%$ vs $39.29\%$, readout-corrected) with no resolved change under $q_2$ trimming ($-0.41/+0.37\;\mathrm{pp}$). These controls constrain effective errors of the tested bridge sequences while leaving unique microscopic allocation open. A companion dual-rail mid-circuit measurement diagnostic (\texttt{SEED-15}) is summarized in Supplemental Material.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

On planar superconducting processors with nearest-neighbor connectivity, nonlocal operations require SWAP chains~\cite{Li2019SABRE} or bridge gates~\cite{Itoko2020Bridge} routed across shared intermediate qubits. While an active working register executes entangling gates, stored multi-qubit coherences are exposed to relaxation and dephasing on each participating qubit, residual longitudinal ($ZZ$) crosstalk~\cite{Yan2018Coupler,Collodo2020Coupler,Sung2021Coupler,Tripathi2022DD}, and minute-scale frequency and relaxation fluctuations~\cite{Klimov2018TLS}. State-dependent phase errors accompanying controlled-phase ($\mathrm{CZ}$) gates are well established on tunable-coupler transmon architectures closely related to \texttt{Tuna-9}~\cite{VallesSanclemente2026,Krinner2020Spectator}, and virtual-$Z$ frame updates provide standard gate-level phase control~\cite{McKay2017VirtualZ}. The folding operation used here is the inverse GHZ encoder, and the four-$\mathrm{CNOT}$ bridge is a standard routing identity~\cite{Itoko2020Bridge}; our contribution is their matched-deadline experimental comparison under symmetric echoes, the isolation of a reproducible preparation-conditioned bridge-qubit phase contrast, and its gate-level virtual-$R_z$ compensation validated with contemporaneous in-shot controls across full-quadrature Bell coherence measurements supplemented by $ZZ$.

In \emph{dwell-aware entanglement compression}, a known three-qubit GHZ memory target is temporarily folded onto a single protected anchor qubit (taking the stored coherence off $q_4, q_2$ and allowing dynamical decoupling~\cite{Viola1999DD} via symmetric two-pulse $X$--$X$ echoes on $q_6$ alone), while a four-$\mathrm{CNOT}$ bridge router~\cite{Itoko2020Bridge} acts ideally as $\mathrm{CX}_{ac}\otimes I_b$ across shared wire $b$ without mid-circuit reset, after which the GHZ state is unfolded. In a preliminary exploratory preprint~\cite{Kadlec2026PassiveCeiling}, un-echoed compression on QuTech \texttt{Tuna-9}~\cite{Last2020QI,QuTech2026Tuna9Docs,Khammassi2018cQASM,QuTech2024cQASM3} preserved genuine multipartite entanglement at $0.8\;\mu\mathrm{s}$ but fell behind distributed decoupling at $1.6\;\mu\mathrm{s}$, motivating echo-protected storage under matched-deadline, time-interleaved schedules.

Building on our open v1.0.0 baseline ($36$ unique jobs, $589\,824$ raw shots~\cite{Kadlec2026PillarBv1}) and v2.0.0 Stage~A release ($64$ primary jobs, $1\,048\,576$ raw shots~\cite{Kadlec2026PillarBv2}), this v2.1 study reports $82$ primary jobs ($1\,343\,488$ raw physical shots, with explicitly labeled readout-corrected estimates in Sec.~\ref{sec:microscopic_d3} and two additional Stage-0 characterization jobs archived outside this primary shot total) on physical QuTech \texttt{Tuna-9}:
\begin{enumerate}
  \item \emph{Matched-echo GHZ compression across $20$ time-interleaved single-basis jobs (Wave~4B, $327\,680$ shots, Sec.~\ref{sec:wave4b}):} Under symmetric $X$--$X$ echoes while executing the four-$\mathrm{CX}$ bridge across $q_2$, all $20$ jobs yield positive paired GHZ witness contrasts, raising the raw five-context GHZ fidelity estimate by $+7.79\;\mathrm{pp}$ at $1.24\;\mu\mathrm{s}$ and $+11.54\;\mathrm{pp}$ at $2.04\;\mu\mathrm{s}$, while transparently recording failed unconditioned pooled Bell criteria during a chronological sign reversal of the real Bell correlators.
  \item \emph{Observation of preparation-conditioned Bell phase contrast (Waves~4E--4F, $6$ jobs, $98\,304$ shots, Sec.~\ref{sec:bell_phase}):} Full-quadrature Bell coherence measurements followed by an identical-working-gate, zero-fold/unfold, in-shot counterbalanced ABBA/BAAB test resolve a $-12.33^\circ$ [$95\%$ shot CI: $-13.45^\circ, -11.21^\circ$] Bell phase contrast between memory preparations $M_0$ and $M_1$ (nominal bridge-entry states $\ket{000}$ and $\ket{111}$).
  \item \emph{Diagnostic interventions, sub-degree virtual-$R_z$ verification, and in-shot gate-level compensation (Stage~A, $28$ v2.0 jobs, $458\,752$ shots, Sec.~\ref{sec:stageA}):} Single-qubit flip interventions identify $q_2$ preparation ($-9.38^\circ$) as the strongest experimental control in the diagnostic set while isolated $q_4, q_6$ contrasts are unresolved, hardware canaries verify sub-degree $R_z$ command discrimination in the tested compilation path and effective timing consistent with a $4\;\mathrm{ns}$ implementation overhead, and a $10$-job ($163\,840$-shot) counterbalanced block acquired seven hours after calibration suppresses $\Delta\phi(M_0 - M_1)$ by $90.7\%$ from $-11.17^\circ$ to $-1.04^\circ$ [$-1.78^\circ,-0.29^\circ$] while satisfying the pre-specified $1.0\;\mathrm{pp}$ non-inferiority margin on phase-optimized mixture Bell fidelity ($\Delta F_{\mathrm{mix,opt}} = -0.20\;\mathrm{pp}$ [$-0.50,+0.09$]).
  \item \emph{Subsequent-window replication, target-state dependence, multi-depth transfer, and four-state diagnostic controls ($18$ new v2.1 jobs, $294\,912$ shots, Sec.~\ref{sec:depth_transfer}):} A second-qubit barrier-separated $10\times$ $R_z$ canary on $q_4$ resolves commands separated by $0.386^\circ$ inside the same $1^\circ$/$5^\circ$ rounding cell ($+4.21^\circ$, $8.3$ shot SE), a $+12.7$--$13.5\;\mathrm{h}$ same-shot $1\times$ Bell block ($81\,920$ shots) confirms $81.9\%$ suppression with $\Delta\lvert C\rvert = -0.0008$ [$-0.0068,+0.0053$], same-epoch $0\times$--$4\times$ comparisons of $q_5 = \ket{0}$ versus $\ket{+}$ resolve a $-31.45^\circ$ splitting at $4\times$ where frozen-$1\times$ trimming reduces the $\ket{0}$ contrast in that window from $-40.44^\circ$ to $+0.87^\circ$ ($+1.57\;\mathrm{pp}$ [$+1.06,+2.07$] reduced-$q_0$ mixture gain), and a four-job ($65\,536$-shot) diagnostic suite ($q_5 \in \{\ket{0},\ket{1},\ket{+},\ket{-}\}$ in one shot, direct $q_5$ $Z$-readout, and standalone $360\;\mathrm{ns}$ edge-$(2,5)$ cross-Ramsey) rejects both pure single-mechanism models, defines effective phase-contrast coefficients ($\delta_{\mathrm{eff}} = -5.14^\circ/\mathrm{CZ}$, $\lambda_{\mathrm{eff}} = -2.93^\circ/\mathrm{bridge}$), establishes a comparable pulse-count-dependent standalone conditional-phase scale, and observes no resolved change in $q_5$ target assignment probabilities under $q_2$ trimming.
\end{enumerate}

The companion dual-rail mid-circuit measurement diagnostic (\texttt{SEED-15}, $7$ physics jobs + $2$ readout brackets archived in v1.0.0) is summarized with unchanged data and retained scope restrictions in Supplemental Material~\cite{SupplementalMaterialB} to keep the main narrative focused on bridge routing and phase compensation. Temporal reset amortization via restless non-Clifford execution on the same processor is reported in a separate companion study~\cite{Kadlec2026ZeroReset}, and two-epoch longitudinal device diagnostics in Ref.~\cite{Kadlec2026Longitudinal}.

\section{Architecture, Protocols, and Estimators}
\label{sec:theory}

\subsection{Device parameters, GHZ folding, and bridge routing}

All circuits ran on physical QuTech \texttt{Tuna-9} (nine transmons with twelve nearest-neighbor edges on the Quantum Inspire planar topology; operational specifics report $20\;\mathrm{ns}$ single-qubit gates, $60\;\mathrm{ns}$ $\mathrm{CZ}$ gates, $800\;\mathrm{ns}$ dispersive readout, and $200$--$500\;\mu\mathrm{s}$ native initialization~\cite{QuTech2026Tuna9Docs}; $16\,384$ shots/job, unmitigated raw histograms, compiled directly in \texttt{cQASM 3.0}~\cite{QuTech2024cQASM3}). Baseline v1.0.0 circuits (Waves~4B, 4E, 4F) used zero $R_z$ gates; v2.0 Stage~A introduces a single hardware-tested virtual $R_z(\theta)$ trim on $q_2$ (Sec.~\ref{sec:stageA}). Session-start diagnostic characterization (\texttt{TUNA9-XRAY}~\cite{Kadlec2026Tuna9Xray}) for v1.0.0 measured $T_1 = (18.5, 18.8, 13.7, 23.0, 18.5)\;\mu\mathrm{s}$ and readout fidelities $(98.6\%, 97.0\%, 98.8\%, 97.3\%, 97.4\%)$ on $(q_0, q_2, q_4, q_5, q_6)$; two ancillary Stage-0 characterization jobs (\texttt{L0\_02}, \texttt{L0\_03}, archived in the Stage-0 file outside the $82$-job primary shot total) measured $T_1 = (9.2, 7.8, 12.6, 19.9, 16.9)\;\mu\mathrm{s}$ and readout $(96.7\%, 99.05\%, 98.9\%, 98.4\%, 97.5\%)$ on the same five qubits (full schedules, readout brackets, and provenance in Supplemental Material~\cite{SupplementalMaterialB}). Within each multi-segment shot, consecutive segments are separated by native \texttt{reset} instructions on the active qubits.

On the planar lattice [Fig.~\ref{fig:fig1}(a)], we assign $(q_6, q_4, q_2)$ to a three-qubit GHZ memory state $\ket{\mathrm{GHZ}^+} = (\ket{000} + \ket{111})/\sqrt{2}$ prepared via $Y_{90}(q_6)$; $\mathrm{CX}(6,4)$; $\mathrm{CX}(4,2)$ ($0$--$220\;\mathrm{ns}$), and assign $(q_0, q_5)$ to a remote working Bell pair routed across shared qubit $q_2$ via the exact four-$\mathrm{CX}$ bridge identity~\cite{Itoko2020Bridge}:
\begin{equation}
  \mathrm{CX}_{0,2}\,\mathrm{CX}_{2,5}\,\mathrm{CX}_{0,2}\,\mathrm{CX}_{2,5} = \mathrm{CX}_{0,5} \otimes I_{2}.
  \label{eq:dirty_bridge}
\end{equation}
Because Eq.~\eqref{eq:dirty_bridge} acts as the identity on $q_2$ in the ideal limit, the remote Bell preparation $Y_{90}(q_0)$ followed by the four-$\mathrm{CX}$ bridge operates without resetting $q_2$, enabling a matched-deadline comparison at $T \in \{1.24, 2.04\}\;\mu\mathrm{s}$ (total pre-rotation durations $1.46$ and $2.26\;\mu\mathrm{s}$ prior to the $20\;\mathrm{ns}$ analysis rotation; full nanosecond timelines in Supplemental Material~\cite{SupplementalMaterialB}):
\begin{itemize}
  \item \emph{Arm~A (Distributed Live GHZ + Symmetric $X$--$X$ Echo):} The GHZ state remains unfolded on $(q_6,q_4,q_2)$ throughout $T$, protected by two symmetric echo pulses $X_{q_6} X_{q_4} X_{q_2}$ starting at $t = 520, 1140\;\mathrm{ns}$ ($1.24\;\mu\mathrm{s}$) or $t = 720, 1740\;\mathrm{ns}$ ($2.04\;\mu\mathrm{s}$) in $1{:}2{:}1$ spacing of pulse centers, while $(q_0,q_5)$ executes Eq.~\eqref{eq:dirty_bridge} across $q_2$ with two Bell echoes ($X_{q_0}X_{q_5}$).
  \item \emph{Arm~B (Compressed Anchor $q_6$ + Symmetric $X$--$X$ Echo):} Immediately after GHZ creation ($220$--$420\;\mathrm{ns}$), $\mathrm{CX}(4,2)$; $\mathrm{CX}(6,4)$ folds the memory onto anchor $q_6$ ($\ket{+} \otimes \ket{00}$ ideally), while $q_6$ receives two symmetric $X_{q_6}$ echoes at the same timestamps during the identical remote Bell bridge; unfolding $\mathrm{CX}(6,4)$; $\mathrm{CX}(4,2)$ over the final $200\;\mathrm{ns}$ restores the three-qubit GHZ state prior to joint readout.
\end{itemize}

\emph{Known-state benchmark boundary:} This experiment benchmarks preservation of a known $\ket{\mathrm{GHZ}^+}$ target under a specified workload; it does not characterize an arbitrary encoded quantum-memory channel. Ideal folding is reversible on the two-dimensional repetition-code subspace, whereas hardware noise may leave $(q_4, q_2)$ excited or correlated.

\subsection{Five-context fidelities, complex Bell coherence, and bridge-wire phase identity}

Measuring the five stabilizing contexts $\{\mathrm{ZZZZZ}, \mathrm{XXXXX}, \mathrm{XYYYY}, \mathrm{YXYXX}, \mathrm{YYXYY}\}$ across $(q_6,q_4,q_2,q_0,q_5)$ defines the five-context GHZ fidelity estimator~\cite{Guhne2010GME}
\begin{align}
  \Fghz = \frac{1}{2}P_{\mathrm{code}} + \frac{1}{8}\bigl(&\langle XXX\rangle - \langle XYY\rangle \nonumber \\
  &- \langle YXY\rangle - \langle YYX\rangle\bigr),
  \label{eq:fghz}
\end{align}
where $P_{\mathrm{code}} = P(000)+P(111)$. On $(q_0,q_5)$, we evaluate the fixed-target Bell fidelity $\Fbell(\ket{\Phi^+}) = \frac{1}{4}(1 + \langle ZZ\rangle + \langle XX\rangle - \langle YY\rangle)$ and the complex off-diagonal Bell coherence
\begin{equation}
  C \equiv C_R + i C_I = \frac{\langle XX\rangle - \langle YY\rangle}{2} + i\,\frac{\langle XY\rangle + \langle YX\rangle}{2},
  \label{eq:bell_coh}
\end{equation}
whose argument $\phi = \arg(C)$ tracks relative phase on $(\ket{00} + e^{i\phi}\ket{11})/\sqrt{2}$, with per-condition phase-optimized fidelity $F_{\mathrm{opt}} = \frac{1}{4}(1 + \langle ZZ\rangle + 2\lvert C\rvert)$. For an equally weighted mixture across memory preparations $M_0$ and $M_1$ with $C_{\mathrm{mix}} = \frac{1}{2}(C_{M_0} + C_{M_1})$ and $\overline{\langle ZZ\rangle} = \frac{1}{2}(\langle ZZ\rangle_{M_0} + \langle ZZ\rangle_{M_1})$, the mixture fidelity to a shared target phase $\varphi_*$ is
\begin{equation}
  F_{\mathrm{mix}}(\varphi_*) = \frac{1 + \overline{\langle ZZ\rangle} + 2\operatorname{Re}\!\left(e^{-i\varphi_*} C_{\mathrm{mix}}\right)}{4},
  \label{eq:fmix_phi}
\end{equation}
and its maximum over one shared target phase common to $M_0$ and $M_1$ is
\begin{equation}
  F_{\mathrm{mix,opt}} \equiv \max_{\varphi_*} F_{\mathrm{mix}}(\varphi_*) = \frac{1 + \overline{\langle ZZ\rangle} + 2\lvert C_{\mathrm{mix}}\rvert}{4}.
  \label{eq:fmix}
\end{equation}
We report $F_{\mathrm{mix,opt}}$ as the phase-optimized fidelity of the equally weighted memory-conditioned mixture, allowing one common target phase for $M_0$ and $M_1$; this differs from fidelity to a pre-specified fixed Bell target (Sec.~\ref{sec:stageA} also reports $F_{\mathrm{mix}}(\varphi_{\mathrm{Base}})$ evaluated at the uncompensated mixture phase).

\emph{Context-pooled estimator scope:} The GHZ and Bell fidelity expressions~\eqref{eq:fghz}--\eqref{eq:fmix} are identities for a common underlying state and a consistent local measurement model (for which $\Fghz > 50\%$ certifies genuine tripartite entanglement). When correlators are acquired in separate measurement-context jobs, the resulting quantities are context-pooled estimators whose interpretation as fidelities of a single physical state requires representative preparation and measurement response across those contexts; reported shot-bootstrap intervals are conditional on the acquired jobs and do not cover arbitrary between-context drift.

\emph{Ideal-unitary compensation identity:} Writing $A = \mathrm{CX}_{0,2}$ and $B = \mathrm{CX}_{2,5}$, inserting a single-qubit $Z$ rotation $R_{z,2}(a) = \exp(-i \frac{a}{2} Z_2)$ on bridge wire $q_2$ between the first $\mathrm{CX}_{0,2}$ and $\mathrm{CX}_{2,5}$ satisfies the exact identity
\begin{equation}
  A\,R_{z,2}(a)\,A = \exp\!\left(-i \frac{a}{2} Z_0 Z_2\right).
  \label{eq:bridge_rect}
\end{equation}
Because $Z_2$ commutes with $B = \mathrm{CX}_{2,5}$, the complete trimmed four-$\mathrm{CX}$ bridge equals $(\mathrm{CX}_{0,5}\otimes I_2)\exp(-i\frac{a}{2}Z_0 Z_2)$. Acting on computational bridge-entry states $q_2 \in \{\ket{0}, \ket{1}\}$ ($Z_2 = \pm 1$), a single-qubit $Z$-phase $a$ on $q_2$ inside the bridge is rectified into opposite relative phases $\pm a$ on $(q_0,q_5)$, generating an ideal differential shift $\Delta\phi(M_0 - M_1) = 2a$ (or $-2\theta$ in submitted hardware angle $\theta$ under \texttt{Tuna-9}'s live inverted $R_z$ sign convention $\mathtt{flip\_rz} = -1$~\cite{Kadlec2026Longitudinal}). Equation~\eqref{eq:bridge_rect} establishes an effective gate-level control knob on computational states $q_2 \in \{\ket{0},\ket{1}\}$; it does not by itself identify the microscopic origin of the uncompensated error, nor does it certify arbitrary-state channel recovery when $q_2$ enters in a superposition.

\emph{Memory-independence null hypothesis:} For an identical working-gate sequence executed alongside distinct memory preparations $M_0$ and $M_1$, if the working-pair input state, effective channel, and measurement POVMs are identical, then $C$ and $\arg(C)$ must be identical ($\Delta\phi = 0$). A resolved contrast $\Delta\phi \neq 0$ rejects this joint null while requiring targeted interventions (Sec.~\ref{sec:stageA}) to test which qubits control the response.

\section{Dwell-Aware GHZ Compression and Chronological Bell Regime Change}
\label{sec:wave4b}

We executed $20$ consecutive single-basis jobs ($327\,680$ raw shots, Wave~4B, 14 Dec 2026) on \texttt{Tuna-9} covering all five contexts across $1.24\;\mu\mathrm{s}$ and $2.04\;\mu\mathrm{s}$ (two jobs per context per deadline), packing three five-qubit segments (\texttt{bit[15]}) per shot in counterbalanced $ABA$/$BAB$ order. For each context, we average repeated segments within each shot, weight $ABA$ and $BAB$ jobs equally, and report shot-level multinomial bootstrap $95\%$ CIs ($2\,000$ resamples) alongside exploratory Welch--Satterthwaite between-job sensitivity intervals ($\nu_{\mathrm{WS}} = 2.90$ at $1.24\;\mu\mathrm{s}$ and $2.33$ at $2.04\;\mu\mathrm{s}$; full formula and chronological audit in Supplemental Material~\cite{SupplementalMaterialB}).

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig1_ghz_compression_wave4b.pdf}
  \caption{Dwell-aware GHZ memory compression across $20$ time-interleaved single-basis jobs (Wave~4B, $327\,680$ unmitigated shots) on QuTech \texttt{Tuna-9}. (a) Planar topology assigning GHZ memory $\{q_6,q_4,q_2\}$ (folded onto anchor $q_6$ under symmetric two-pulse $X$--$X$ echoes) and remote four-$\mathrm{CX}$ bridge Bell pair $(q_0,q_5)$ across shared wire $q_2$. (b) Raw five-context GHZ fidelity estimates showing compression gains of $+7.79\;\mathrm{pp}$ at $1.24\;\mu\mathrm{s}$ and $+11.54\;\mathrm{pp}$ at $2.04\;\mu\mathrm{s}$ over matched-echo distributed storage. (c) Chronological per-job paired contrasts in the sign-adjusted GHZ witness contribution: all $20$ jobs are positive; green shading marks the high-transverse-correlation \texttt{STATE-H} Bell window (jobs $13$--$17$; post-hoc Arm~B composite $\Fbell = 73.8$--$77.4\%$ assuming separately measured $\langle ZZ\rangle$ applies).}
  \label{fig:fig1}
\end{figure*}

\begin{table*}[t]
\caption{Unmitigated five-context Wave~4B GHZ and Bell fidelity estimates (20 time-interleaved $ABA$/$BAB$ single-basis jobs, $327\,680$ raw shots; equal job weights; shot-level bootstrap $95\%$ CIs in brackets and exploratory Welch--Satterthwaite between-job $95\%$ intervals), plus post-hoc composite \texttt{STATE-H} Bell estimates.}
\label{tab:wave4b}
\footnotesize
\begin{ruledtabular}
\begin{tabular}{lcccc}
Metric & \multicolumn{2}{c}{Deadline $1.24\;\mu\mathrm{s}$ (10 jobs)} & \multicolumn{2}{c}{Deadline $2.04\;\mu\mathrm{s}$ (10 jobs)} \\
\colrule
 & Arm~A (Live+$X$--$X$) & Arm~B (Comp+$X$--$X$) & Arm~A (Live+$X$--$X$) & Arm~B (Comp+$X$--$X$) \\
\colrule
Five-context $\Fghz$ (\%) & $67.91$ $[67.64, 68.17]$ & $\mathbf{75.70}$ $[75.46, 75.93]$ & $61.32$ $[61.03, 61.63]$ & $\mathbf{72.86}$ $[72.61, 73.12]$ \\
$\Delta\Fghz$ ($B-A$, pp) & \multicolumn{2}{c}{$\mathbf{+7.79}$ $[+7.42, +8.14]$ (WS $[+3.90, +11.69]$)} & \multicolumn{2}{c}{$\mathbf{+11.54}$ $[+11.15, +11.93]$ (WS $[+9.22, +13.85]$)} \\
\colrule
Pooled $\Fbell$ (\%, uncond.) & $44.66$ $[44.39, 44.92]$ & $43.45$ $[43.18, 43.71]$ & $47.71$ $[47.43, 48.00]$ & $46.59$ $[46.32, 46.86]$ \\
$\Delta\Fbell$ ($B-A$, pp)\footnote{Pooled Bell contrast depends on the \texttt{STATE-L}/\texttt{STATE-H} regime mix: Arm~B is $-2.40$ / $-3.12\;\mathrm{pp}$ lower inside \texttt{STATE-L} and $+2.37$ / $+2.34\;\mathrm{pp}$ higher inside \texttt{STATE-H}.} & \multicolumn{2}{c}{$-1.21$ $[-1.59, -0.84]$ (Crit.~3 PASS)} & \multicolumn{2}{c}{$-1.12$ $[-1.51, -0.73]$ (Crit.~3 PASS)} \\
Joint LB $\Fghz+\Fbell-1$ (\%) & $12.56$ $[12.19, 12.94]$ & $19.15$ $[18.79, 19.49]$ & $9.04$ $[8.62, 9.46]$ & $19.45$ $[19.08, 19.82]$ \\
\colrule
Post-hoc \texttt{STATE-H} $\Fbell$ (\%)\footnote{Post-hoc composite estimate assuming separately measured $\langle ZZ\rangle$ from jobs 1, 2, 19, 20 applies to jobs 13--17; does not establish a simultaneous GHZ-and-Bell certificate for jobs 13--17.} & $75.03$ & $77.40$ ($+2.37\;\mathrm{pp}$) & $71.46$ & $73.79$ ($+2.34\;\mathrm{pp}$) \\
\end{tabular}
\end{ruledtabular}
\end{table*}

Table~\ref{tab:wave4b} and Fig.~\ref{fig:fig1} summarize Wave~4B:
\begin{enumerate}
  \item \emph{Consistent dwell-aware GHZ compression advantage ($20/20$ positive paired contrasts):} All $20$ jobs yielded positive paired contrasts in the sign-adjusted GHZ witness contribution [Fig.~\ref{fig:fig1}(c)], lifting raw five-context $\Fghz$ by $+7.79\;\mathrm{pp}$ at $1.24\;\mu\mathrm{s}$ (shot CI $[+7.42,+8.14]\;\mathrm{pp}$; WS $[+3.90,+11.69]\;\mathrm{pp}$) and $+11.54\;\mathrm{pp}$ at $2.04\;\mu\mathrm{s}$ (shot CI $[+11.15,+11.93]\;\mathrm{pp}$; WS $[+9.22,+13.85]\;\mathrm{pp}$), passing pre-specified Criterion~2 under both intervals. Because Wave~4B included no un-echoed control arm, this comparison does not isolate the echo as the sole cause of the difference from Ref.~\cite{Kadlec2026PassiveCeiling}.
  \item \emph{Transparent criterion failures and chronological Bell correlator sign change:} While Criterion~3 (pooled $\Delta\Fbell$ lower bound $>-2.0\;\mathrm{pp}$) passed on the pooled mix, \emph{unconditioned pooled Criterion~1 ($\Fbell\;\mathrm{LB} > 50\%$) and Criterion~4 ($\Fghz+\Fbell-1$ confidence LB $> 50\%$) failed} ($\Fbell = 43.45$--$47.71\%$). Chronological inspection [Fig.~\ref{fig:fig1}(c)] shows two transitions separating \texttt{STATE-L} (jobs $3$--$12, 18$: $\langle XX\rangle \in [-0.26,-0.14]$, $\langle YY\rangle \in [+0.17,+0.25]$) from \texttt{STATE-H} (jobs $13$--$17$: $\langle XX\rangle = +0.58$--$+0.68$, $\langle YY\rangle = -0.59$--$-0.65$), where post-hoc composite estimates reach $77.40\%$ and $73.79\%$ for Arm~B assuming separately measured $\langle ZZ\rangle$ applies; these post-hoc estimates do not establish a simultaneous GHZ-and-Bell certificate for jobs $13$--$17$.
\end{enumerate}

Three explicit scope boundaries govern Wave~4B: all $20$ jobs come from a single day (14 Dec 2026) without a no-bridge control arm, Wave~4B measured only the real Bell quadrature ($\langle XX\rangle, \langle YY\rangle$), and the imaginary GHZ quadrature was not measured (so coherent GHZ phase error is not separated from dephasing).

\section{Observation of Preparation-Conditioned Bell Phase Contrast}
\label{sec:bell_phase}

\subsection{Full-quadrature Wave 4E coherence and Wave 4F ABBA/BAAB confirmation}

On 15 Dec 2026 (post-recalibration epoch), a four-job $A$--$B$--$B$--$A$ full-quadrature Bell benchmark at $2.04\;\mu\mathrm{s}$ (\texttt{w4e\_08}--\texttt{11}, $65\,536$ shots, \texttt{bit[18]}, nine segments per shot) yielded complex-pooled coherences $\arg(C_{\mathrm{Arm\,A}}) = -14.29^\circ$ versus $\arg(C_{\mathrm{Arm\,B}}) = -20.13^\circ$, a phase offset of $\Delta\phi(B - A) = -5.84^\circ$ [$95\%$ shot CI: $-6.54^\circ, -5.15^\circ$] [Fig.~\ref{fig:fig2}(a)] (pooled $F_{\mathrm{opt}} = 67.99\%$ for Arm~A vs $73.15\%$ for Arm~B, with $\langle ZZ\rangle_A = 0.5380$ vs $\langle ZZ\rangle_B = 0.6198$, driven mainly by the second chronological pair: $+0.07\;\mathrm{pp}$ vs $+10.26\;\mathrm{pp}$).

To compare both preparations within each shot and remove fold/unfold $\mathrm{CX}$ gates, we executed two identical-working-gate in-shot counterbalanced jobs (\texttt{w4f\_03} ABBA and \texttt{w4f\_04} BAAB, $32\,768$ shots, \texttt{bit[16]}, eight $2\,080\;\mathrm{ns}$ segments per shot; exact $14$-step schedule in Supplemental Material~\cite{SupplementalMaterialB}). Both arms ran the identical four-$\mathrm{CX}$ bridge ($820$--$1220\;\mathrm{ns}$), Bell echoes ($1420, 1840\;\mathrm{ns}$), and analysis rotations on $(q_0,q_5)$, switching only the initial memory flip $X^{\otimes 3}$ on $(q_6,q_4,q_2)$ so nominal bridge-entry states are $\ket{000}$ ($M_0$) and $\ket{111}$ ($M_1$).

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig2_bell_phase_metrology.pdf}
  \caption{Observation of the preparation-conditioned Bell phase contrast across Waves~4E and 4F ($98\,304$ unmitigated shots, 15 Dec 2026; complex-pooled estimators). (a) Complex coherence plane comparing Wave~4F identical-working-gate preparations $M_1$ ($\ket{111}$, $-8.33^\circ$) and $M_0$ ($\ket{000}$, $-20.66^\circ$), their complex midpoint $(C_0+C_1)/2$ ($-14.33^\circ$), and Wave~4E Arm~A (live GHZ, $-14.29^\circ$) / Arm~B (compressed, $-20.13^\circ$). (b) In-shot counterbalanced contrast $\Delta\phi(M_0 - M_1)$: ABBA ($-12.32^\circ$) and BAAB ($-12.33^\circ$) complex-pool to $-12.33^\circ$ [$95\%$ shot CI: $-13.45^\circ, -11.21^\circ$]. (c) Same-session angle consistency check.}
  \label{fig:fig2}
\end{figure*}

\begin{table*}[t]
\caption{Identical-working-gate in-shot Bell phase observation (Wave~4F \texttt{w4f\_03} ABBA and \texttt{w4f\_04} BAAB, $5\,000$ shot-level multinomial bootstrap resamples) and same-day Wave~4E reference.}
\label{tab:bell_phase}
\footnotesize
\begin{ruledtabular}
\begin{tabular}{lccccc}
Dataset & First / Second Arm & $\lvert C\rvert$ & $\arg(C)$ (deg) & $\Delta\phi$ (deg) [$95\%$ shot CI] & $\Delta\lvert C\rvert$ [$95\%$ shot CI] \\
\colrule
\texttt{w4f\_03} (ABBA) & $M_0$ / $M_1$ & $0.478$ / $0.512$ & $-20.54$ / $-8.22$ & $-12.32$ $[-14.05, -10.59]$ & $-0.0338$ $[-0.0473, -0.0207]$ \\
\texttt{w4f\_04} (BAAB) & $M_0$ / $M_1$ & $0.563$ / $0.584$ & $-20.76$ / $-8.43$ & $-12.33$ $[-13.80, -10.87]$ & $-0.0212$ $[-0.0340, -0.0083]$ \\
\textbf{Pooled W4F} & $\mathbf{M_0}$ / $\mathbf{M_1}$ & $0.520$ / $0.548$ & $\mathbf{-20.66}$ / $\mathbf{-8.33}$ & $\mathbf{-12.33}$ $\mathbf{[-13.45, -11.21]}$ & $-0.0275$ $[-0.0371, -0.0185]$ \\
\colrule
W4F $(C_0+C_1)/2$ & Equal mix & $0.531$ & $-14.33$ & --- & --- \\
W4E \texttt{w4e\_08..11} & Arm~B / Arm~A & $0.653$ / $0.591$ & $-20.13$ / $-14.29$ & $-5.84$ $[-6.54, -5.15]$ (cross-job) & $+0.0623$ $[+0.0560, +0.0687]$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

Table~\ref{tab:bell_phase} and Fig.~\ref{fig:fig2} show that \texttt{w4f\_03} ($-12.32^\circ$) and \texttt{w4f\_04} ($-12.33^\circ$) complex-pool to $\Delta\phi(M_0 - M_1) = -12.33^\circ$ [$-13.45^\circ, -11.21^\circ$], rejecting the memory-independence null hypothesis. While v1.0.0 established preparation dependence of the working-pair response, it left open whether the shift was controlled by true spectators ($q_4, q_6$), post-bridge idle timing, or the shared bridge wire $q_2$ itself.

\section{Gate-Level Diagnostics and Compensation of Bridge-Qubit Phase}
\label{sec:stageA}

On 16 Dec 2026, we executed $28$ new lossless Stage~A jobs ($458\,752$ raw shots; full provenance in Supplemental Material~\cite{SupplementalMaterialB}) to probe which qubits control the $-12.33^\circ$ contrast, directly test virtual-$R_z$ command discrimination and effective timing, and validate gate-level phase compensation with contemporaneous in-shot controls across full-quadrature Bell coherence measurements supplemented by $ZZ$.

\subsection{Single-qubit diagnostic interventions and inside-bridge delay scan}

Using the exact $2\,080\;\mathrm{ns}$ Wave~4F schedule, we selectively restricted the $M_0/M_1$ preparation flip to individual qubits ($q_2$-only, $q_4$-only, $q_6$-only), shifted the post-bridge memory flip onto Bell echo \#2 (\texttt{LA\_05}), inserted a logically equivalent Pauli-dressed bridge $A;B;X_2;A;B;(X_2 X_5)$ (\texttt{LA\_09}, adding $40\;\mathrm{ns}$ and verified by exact $8\times 8$ matrix check), and scanned an additional $+200\;\mathrm{ns}$ (\texttt{wait(10)}) delay directly inside the bridge window between $\mathrm{CX}_{0,2}$ and $\mathrm{CX}_{2,5}$ (\texttt{LA3\_00b}). Results are summarized in Fig.~\ref{fig:fig3}(a) and Table~\ref{tab:stageA}:
\begin{itemize}
  \item \emph{Single-qubit preparation controls:} Changing only the $q_2$ preparation produced a complex-pooled phase contrast of $-9.38^\circ$ [$-10.38^\circ, -8.36^\circ$] across counterbalanced ABBA ($-9.90^\circ$) and BAAB ($-8.79^\circ$), compared to $-11.61^\circ$ [$-12.93^\circ, -10.25^\circ$] for the same-epoch all-three baseline (\texttt{LA\_06}), whereas the isolated $q_4$ ($+0.27^\circ$ [$-1.06^\circ,+1.58^\circ$]) and $q_6$ ($+0.21^\circ$ [$-1.03^\circ,+1.47^\circ$]) preparation contrasts were not resolved at the present precision. These interventions identify $q_2$ preparation as the strongest experimental control in this diagnostic set, but do not quantitatively partition the uncompensated response into gate, idle, preparation, and measurement contributions.
  \item \emph{Timing and bridge-structure probes:} Shifting the post-bridge memory flip onto Bell echo \#2 (\texttt{LA\_05}) left a strong contrast of $-10.19^\circ$ [$-11.68^\circ,-8.63^\circ$], and the Pauli-dressed bridge (\texttt{LA\_09}) retained the same negative sign at $-8.12^\circ$ [$-9.56^\circ,-6.67^\circ$]. Inserting an additional $200\;\mathrm{ns}$ delay inside the bridge window (\texttt{LA3\_00b}) produced a phase contrast of $-14.79^\circ$ [$-15.93^\circ,-13.62^\circ$] (differing by $-3.62 \pm 0.70^\circ$ from the unmatched same-day R3 pooled baseline $-11.17^\circ$, and by $-3.18 \pm 0.90^\circ$ from the earlier \texttt{LA\_06} baseline $-11.61^\circ$). We report this as an exploratory timing-sensitivity measurement; inferring the fraction of the native contrast attributable to idle detuning would require a matched zero-delay reference and a validated model of phase accumulation throughout the driven bridge sequence.
  \item \emph{Relation to per-$\mathrm{CZ}$ phase errors:} Per-$\mathrm{CZ}$ phase errors of several degrees exist on this processor (e.g., an ancillary same-day $4\times\mathrm{CZ}$ quadrature check on edge $(0,2)$ measured $\delta_{\mathrm{CZ}} = -4.18^\circ/\mathrm{CZ}$ and local phase $\phi_{\mathrm{loc}} = -6.19^\circ/\mathrm{CZ}$, alongside left-handed single-qubit gate parity~\cite{Kadlec2026Longitudinal}). A local $Z$ phase on $q_2$ accumulated between the two $\mathrm{CX}_{0,2}$ operations, including during the first $\mathrm{CX}_{2,5}$, is one contribution transformed as in Eq.~\eqref{eq:bridge_rect}; this contribution was not demodulated separately here.
\end{itemize}

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig3_bridge_localization_and_compensation.pdf}
  \caption{Stage~A diagnostic interventions, hardware virtual-$R_z$ canaries, and in-shot paired compensation on physical QuTech \texttt{Tuna-9} ($28$ new v2.0 jobs, $458\,752$ unmitigated shots, 16 Dec 2026; $95\%$ shot bootstrap CIs). (a) Single-qubit diagnostic interventions and exploratory $+200\;\mathrm{ns}$ inside-bridge window delay scan identifying $q_2$ preparation ($-9.38^\circ$) as the strongest experimental control while isolated $q_4, q_6$ contrasts are unresolved. (b) Direct $16\times$-CPMG non-mergeable hardware verification of sub-degree $R_z$ command discrimination on $q_2$ (\texttt{LA3\_00a}): measured angles track the linear response rather than the documented $5^\circ$ quantization stairstep ($-1.25^\circ$: $+30.8\sigma$; $-5.386^\circ$ vs $-5.000^\circ$: $+7.4\sigma$); inset shows the $q_1$ timing canary ($t_{\mathrm{eff}} = 3.94\;\mathrm{ns}\;[3.65, 4.23]$ per $R_z$, conditional on \texttt{L0\_02/03}; barrier $+0.084\;\mathrm{ns}\;[-0.208, +0.377]$). (c) Closed-loop linear calibration sweep (R1, slope $-1.85^\circ/^\circ$), epoch-interleaved Opt1 (R2, $-6.357^\circ$), and the $7$-hour-later $10$-job ($163\,840$-shot) in-shot paired Bell coherence block (R3, frozen $\theta_{\mathrm{lock}} = -5.386^\circ$), reducing $\Delta\phi$ by $90.7\%$ ($-11.17^\circ \to -1.04^\circ$, pooled $\pm 2.0^\circ$ TOST PASS) with $\Delta F_{\mathrm{mix,opt}} = -0.20\;\mathrm{pp}$ [$-0.50,+0.09$] satisfying the $1.0\;\mathrm{pp}$ non-inferiority margin.}
  \label{fig:fig3}
\end{figure*}

\subsection{Direct hardware verification of sub-degree virtual \texorpdfstring{$R_z$}{Rz} command discrimination and effective timing}

Because \texttt{Tuna-9} operational documentation states $5^\circ$ ($\pi/36$) quantization for arbitrary rotations~\cite{QuTech2026Tuna9Docs}, claiming sub-$5^\circ$ phase calibration requires direct hardware verification that submitted angles such as $-6.357^\circ$ and $-5.386^\circ$ are executed distinctly rather than rounded to $-5^\circ$. In canary job \texttt{LA3\_00a} (\texttt{bit[18]}, $16\,384$ shots), we tested six angles $\theta \in \{0^\circ, -1.250^\circ, -2.500^\circ, -5.000^\circ, -5.386^\circ, -6.357^\circ\}$ on bridge qubit $q_2$ using a $16\times$ CPMG-echoed non-mergeable amplifier $[R_z(+\theta); \mathrm{barrier}; X; \mathrm{barrier}; R_z(-\theta); \mathrm{barrier}; X; \mathrm{barrier}]^8$, measuring both $X$ and $Y$ quadratures [Fig.~\ref{fig:fig3}(b)]. Separating every $R_z(\pm\theta)$ with physical $X$ gates and barriers separates consecutive $R_z(\pm\theta)$ instructions in the \texttt{cQASM} source while echoing out static detuning and amplifying the executed rotation by $16\times$.

Measured phases ($\mathrm{vis} = 0.9505$--$0.9641$; empirical linear gain near $0.96$) establish sub-degree command discrimination in the tested compilation path and refute independent $5^\circ$ quantization:
$-1.250^\circ$ yielded $+21.57^\circ$ vs $+2.33^\circ$ at $0^\circ$ ($\Delta = +19.24^\circ\;[+18.00^\circ,+20.45^\circ]$, $+30.8\sigma$);
$-5.000^\circ$ yielded $+79.15^\circ$;
$-5.386^\circ$ yielded $+83.96^\circ$ ($\Delta$ vs $-5.000^\circ = +4.81^\circ\;[+3.54^\circ,+6.05^\circ]$, $+7.4\sigma$);
and $-6.357^\circ$ yielded $+100.14^\circ$ ($\Delta$ vs $-5.000^\circ = +20.99^\circ$, $+33.3\sigma$; $\Delta$ vs $-5.386^\circ = +16.18^\circ$, $+24.7\sigma$).
(The intermediate point $-2.500^\circ$ yielded $+40.73^\circ$, $\Delta = +38.39^\circ$ vs $0^\circ$, but sits on a $5^\circ$-grid rounding boundary and is therefore not used as a standalone refutation of $5^\circ$ quantization. The resolved responses establish discrimination of selected commands separated by less than one degree and reject independent nearest-$5^\circ$ rounding in this compilation path; they do not determine the smallest implemented phase increment.)

In the remaining six bits of \texttt{LA3\_00a}, we probed effective $R_z$ and barrier timing on detuned qubit $q_1$ ($\Delta f = +933.2\;\mathrm{kHz}$ measured earlier in ancillary jobs \texttt{L0\_02}/\texttt{L0\_03}, vs $+929.9\;\mathrm{kHz}$ in \texttt{L0\_01} alongside live $\mathtt{flip\_rz}=-1$ on $q_4$ and $q_0$ $X$-input branch survival $97.43\%$ for virtual-$R_z$ $Y$ vs $95.82\%$ for $Y_{90};Y_{90}$). Comparing bare $0\times R_z$ Ramsey ($+7.16^\circ$, $2$ barriers) against $12\times R_z(30.0^\circ) = 360^\circ$ ($+23.06^\circ$, $3$ barriers; $\Delta = +15.90^\circ\;[+14.70^\circ,+17.03^\circ]$, $26.7$ shot SE) and attributing the additional Ramsey phase to elapsed time at fixed \texttt{L0\_02}/\texttt{L0\_03} detuning yields an effective duration per submitted $R_z$ instruction of
\begin{equation}
  t_{\mathrm{eff}} = \frac{15.90^\circ}{12 \times 360^\circ \times 0.9332\;\mathrm{MHz}} = 3.94\;\mathrm{ns},
  \label{eq:rz_4ns}
\end{equation}
with a conditional shot-noise $95\%$ interval of $[3.65, 4.23]\;\mathrm{ns}$ ($\mathrm{SE} = 0.15\;\mathrm{ns}$; $3.96\;\mathrm{ns}$ under \texttt{L0\_01} detuning). This is consistent with a $4\;\mathrm{ns}$ implementation overhead (cf.\ the $4\;\mathrm{ns}$ Q1-core execution cadence in Qblox sequencers~\cite{Qblox2026Sequencer}, distinct from real-time queue playback), though a single Ramsey phase shift does not independently identify the compiled real-time sequencer schedule or uniquely rule out residual frame-gain contributions. Adding $11$ intermediate barriers ($3 \to 14$ barriers) shifted the phase by $+0.31^\circ\;[-0.78^\circ,+1.39^\circ]$, corresponding to $+0.084\;\mathrm{ns}\;[-0.208,+0.377]\;\mathrm{ns}$ ($\mathrm{SE} = 0.15\;\mathrm{ns}$): no resolved additional barrier-associated delay was observed in this canary. In R2, R2b, R3, and all v2.1 trimmed circuits (whereas R1 sweep jobs \texttt{LA\_07}/\texttt{08} used a separate $R_z$ layer with $231$ vs $223$ barriers), the virtual-$R_z$ trim on $q_2$ is placed in the same barrier-delimited scheduling region as the existing $20\;\mathrm{ns}$ $R_y(-\pi/2)$ pulse on $q_5$ immediately preceding $\mathrm{CZ}(2,5)$, adding no source-level pulse layer or barrier; under parallel scheduling of these operations~\cite{QuTech2026Tuna9Docs}, the nominal source-level circuit duration is unchanged.

\subsection{Closed-loop calibration and 10-job in-shot paired Bell coherence verification}

In Stage~A Round~1 (executed chronologically as $0^\circ, +10^\circ, -10^\circ$ in \texttt{LA\_06, LA\_07, LA\_08}), sweeping $R_z(\theta)\,q_2$ over $\theta \in \{-10^\circ, 0^\circ, +10^\circ\}$ shifted $\Delta\phi(M_0 - M_1)$ linearly across $+6.66^\circ, -11.61^\circ, -30.29^\circ$ (slope $m = -1.85 \pm 0.05^\circ/^\circ$, intercept $-11.75^\circ$; Table~\ref{tab:stageA}), giving Iteration-1 zero-crossing $\theta_1^* = -6.357^\circ$. In Round~2 (\texttt{LA2\_01..04}, epoch-palindromic \texttt{Base\_ABBA}--\texttt{Opt1\_ABBA}--\texttt{Opt1\_BAAB}--\texttt{Base\_BAAB}, $223$ identical barriers per job), $\theta_1^*$ shifted pooled $\Delta\phi$ from $-10.99^\circ$ [$-11.83^\circ,-10.14^\circ$] to $+1.98^\circ$ [$+1.09^\circ,+2.86^\circ$] ($+12.97^\circ$ shift, implied slope $-2.04 \pm 0.10^\circ/^\circ$; $82.0\%$ reduction; pooled $\pm 3.0^\circ$ TOST PASS, though individual \texttt{Opt1\_BAAB} reached $+3.13^\circ$). However, Round~2 exhibited a between-job modulus drop ($\Delta\lvert C\rvert = -0.0357$ [$-0.0413,-0.0301$], from $0.7208$ to $0.6851$), and a subsequent 2-job secant refinement at $\theta_2^* = -5.386^\circ$ (\texttt{LA2b\_01..02}, finished $03{:}33{:}50\;\mathrm{UTC}$ without a concurrent \texttt{Base}) gave pooled $+0.57^\circ$ [$-0.39^\circ,+1.52^\circ$] with a $4.24 \pm 0.98^\circ$ ($4.3$ shot SE) split between ABBA ($-1.43^\circ$) and BAAB ($+2.82^\circ$).

\begin{table*}[t]
\caption{Complete Stage~A diagnostic interventions, closed-loop calibration (R1--R2b), and $7$-hour-later $10$-job in-shot paired Bell coherence + $ZZ$ verification (R3, $163\,840$ shots, frozen $\theta_{\mathrm{lock}} = -5.386^\circ$, $5\,000$ shot-level multinomial bootstrap resamples). Tabulated $\lvert C\rvert = \frac{1}{2}(\lvert C_{M_0}\rvert + \lvert C_{M_1}\rvert)$; $F_{\mathrm{mix,opt}}$ is defined in Eq.~\eqref{eq:fmix}, and $\Delta F$ denotes $\Delta F_{\mathrm{mix,opt}}$ in percentage points.}
\label{tab:stageA}
\scriptsize
\begin{ruledtabular}
\begin{tabular}{llccccc}
Stage / Jobs & Arm / Protocol & $\lvert C\rvert$ & $\langle ZZ\rangle$ & $\Delta\phi$ (deg) [$95\%$ CI] & $F_{\mathrm{mix,opt}}$ & Key Paired Contrast / Verdict \\
\colrule
R1 \texttt{LA\_01+02} (32k) & $q_2$-only pooled & $0.62$ & --- & $-9.38$ $[-10.38,-8.36]$ & --- & Strongest single-qubit control \\
R1 \texttt{LA\_03}/\texttt{04} (16k ea.) & $q_4$-only / $q_6$-only & $0.64$/$0.68$ & --- & $+0.27$ / $+0.21$ ($\pm 1.3$) & --- & Unresolved at present precision \\
R1 \texttt{LA\_05}/\texttt{09} (16k ea.) & Late-flip / Pauli-bridge & $0.57$/$0.59$ & --- & $-10.19$ / $-8.12$ & --- & Same sign; partial reduction \\
R3 \texttt{LA3\_00b} (16k) & $+200\;\mathrm{ns}$ delay & $0.72$ & --- & $-14.79$ $[-15.93,-13.62]$ & --- & Exploratory ($-3.62^\circ$ vs R3 Base) \\
R1 \texttt{LA\_08,06,07} (49k) & Sweep $-10,0,+10^\circ$ & $0.59$--$0.64$ & --- & $+6.66, -11.61, -30.29$ & --- & Slope $-1.85 \pm 0.05^\circ/^\circ$ \\
\colrule
R2 \texttt{LA2\_01,04} (32k) & Epoch Base ($0^\circ$) & $0.7208$ & --- & $-10.99$ $[-11.83,-10.14]$ & --- & Cross-job $\Delta\lvert C\rvert = -0.0357$ \\
R2 \texttt{LA2\_02,03} (32k) & Epoch Opt1 ($-6.36^\circ$) & $0.6851$ & --- & $+1.98$ $[+1.09,+2.86]$ & --- & $82.0\%$ red.; slope $-2.04 \pm 0.10$ \\
R2b \texttt{LA2b\_01,02} (32k) & Opt2 ($-5.39^\circ$, no Base) & $0.6510$ & --- & $+0.57$ $[-0.39,+1.52]$ & --- & ABBA $-1.43^\circ$ vs BAAB $+2.82^\circ$ \\
\colrule
\textbf{R3 \texttt{FWD} Base} (81k) & In-shot Base ($0^\circ$) & $0.5403$ & $0.4846$ & $-10.50$ $[-11.57,-9.38]$ & $64.02\%$ & Shift $+10.36^\circ$ $[+8.81,+11.91]$ \\
\textbf{R3 \texttt{FWD} Trim} (81k) & In-shot Trim ($-5.39^\circ$) & $0.5344$ & $0.4855$ & $\mathbf{-0.13}$ $\mathbf{[-1.20,+0.95]}$ & $63.86\%$ & $\mathbf{98.7\%}$; $<2^\circ$ TOST; $\Delta F = -0.16$ \\
\textbf{R3 \texttt{REV} Base} (81k) & In-shot Base ($0^\circ$) & $0.5589$ & $0.5230$ & $-11.81$ $[-12.84,-10.78]$ & $65.87\%$ & Shift $+9.89^\circ$ $[+8.37,+11.35]$ \\
\textbf{R3 \texttt{REV} Trim} (81k) & In-shot Trim ($-5.39^\circ$) & $0.5536$ & $0.5181$ & $\mathbf{-1.92}$ $\mathbf{[-2.98,-0.89]}$ & $65.63\%$ & $\mathbf{83.8\%}$; $<3^\circ$ TOST; $\Delta F = -0.24$ \\
\textbf{R3 POOL Base} (163k) & In-shot Base ($0^\circ$) & $0.5496$ & $0.5038$ & $\mathbf{-11.17}$ $\mathbf{[-11.89,-10.41]}$ & $\mathbf{64.94\%}$ & Shift $\mathbf{+10.13^\circ}$ $[+9.06,+11.15]$ \\
\textbf{R3 POOL Trim} (163k) & In-shot Trim ($-5.39^\circ$) & $0.5439$ & $0.5018$ & $\mathbf{-1.04}$ $\mathbf{[-1.78,-0.29]}$ & $\mathbf{64.74\%}$ & $\mathbf{90.7\%}$; $<2^\circ$ TOST; $\Delta F = \mathbf{-0.20}$ \\
\end{tabular}
\end{ruledtabular}
\end{table*}

To pair the Base--Trim and $M_0$--$M_1$ comparisons within every acquired measurement-context job and directly evaluate the required Bell-fidelity correlators, we executed a $10$-job ($163\,840$-shot) counterbalanced block (\texttt{LA3\_01..10}) approximately seven hours after R2b at the pre-registered frozen angle $\theta_{\mathrm{lock}} = -5.386^\circ$. Each job measures one of the five Bell bases $\{\mathrm{XX}, \mathrm{YY}, \mathrm{XY}, \mathrm{YX}, \mathrm{ZZ}\}$, packing all four conditions $\{\mathrm{Base}\,M_0, \mathrm{Base}\,M_1, \mathrm{Trim}\,M_0, \mathrm{Trim}\,M_1\}$ palindromically inside every single physical shot (\texttt{bit[18]}, $8$ Bell segments in \texttt{FWD} order $[\mathrm{B}_0,\mathrm{B}_1,\mathrm{T}_0,\mathrm{T}_1,\mathrm{T}_1,\mathrm{T}_0,\mathrm{B}_1,\mathrm{B}_0]$ followed chronologically by mirror \texttt{REV} order $[\mathrm{T}_1,\mathrm{T}_0,\mathrm{B}_1,\mathrm{B}_0,\mathrm{B}_0,\mathrm{B}_1,\mathrm{T}_0,\mathrm{T}_1]$), plus two in-shot readout sentinels ($b_{16} = \mathrm{RO}_0(q_0)$, $b_{17} = \mathrm{RO}_1(q_5)$) monitored via a Clopper--Pearson burn-in $[L,U]$ nonnegative supermartingale~\cite{Howard2020Supermartingale} (full estimator, bootstrap, and sentinel specification in Supplemental Material~\cite{SupplementalMaterialB}). Because $\arg(C)$ and Bell fidelities are assembled across separate single-basis jobs, a job-dependent readout scale enters all four in-shot conditions within each job as a common factor rather than canceling automatically across different basis jobs; we therefore check sentinel-based readout-scale sensitivity explicitly below.

Table~\ref{tab:stageA} and Fig.~\ref{fig:fig3}(c) establish four results:
\begin{enumerate}
  \item \emph{Validation at a frozen angle seven hours after calibration ($90.7\%$ point reduction):} Pooled across all $10$ jobs ($163\,840$ shots), uncompensated \texttt{Base} remains at $\Delta\phi = -11.17^\circ$ [$-11.89^\circ,-10.41^\circ$], while co-scheduled \texttt{Trim} ($\theta_{\mathrm{lock}} = -5.386^\circ$) reduces it to $-1.04^\circ$ [$-1.78^\circ,-0.29^\circ$] ($2.7\sigma$ from zero)---a within-shot paired shift of $+10.13^\circ$ [$+9.06^\circ,+11.15^\circ$] ($90.7\%$ point reduction; implied slope $-1.88 \pm 0.10^\circ/^\circ$).
  \item \emph{Equivalence criteria across both orderings and pooled:} Separating standard $\alpha = 0.05$ TOST ($90\%$ two-sided CI) from reported $95\%$ CIs ($\alpha = 0.025$ per tail), both orderings meet the pre-specified $\pm 3.0^\circ$ equivalence criterion and the pooled estimate meets $\pm 2.0^\circ$: \texttt{FWD} gives $-0.13^\circ$ ($90\%$ CI [$-1.03^\circ,+0.79^\circ$]; $95\%$ CI [$-1.20^\circ,+0.95^\circ$], $98.7\%$ point reduction), \texttt{REV} gives $-1.92^\circ$ ($90\%$ CI [$-2.81^\circ,-1.04^\circ$], $0.19^\circ$ inside $-3^\circ$; $95\%$ CI [$-2.98^\circ,-0.89^\circ$], unrounded lower bound $-2.985^\circ$ at $5\,000$ resamples and $-2.953^\circ$ to $-2.967^\circ$ across five independent $20\,000$-resample seeds, $83.8\%$ point reduction), and pooled gives $-1.04^\circ$ ($90\%$ CI [$-1.66^\circ,-0.41^\circ$]; $95\%$ CI [$-1.78^\circ,-0.29^\circ$]). Note that \texttt{FWD} and \texttt{REV} were acquired sequentially and are thus time-coupled. The estimated paired phase shifts were similar in \texttt{FWD} ($+10.36^\circ$) and \texttt{REV} ($+9.89^\circ$; difference $+0.47 \pm 1.10^\circ$, $95\%$ CI [$-1.68^\circ,+2.62^\circ$]); their difference was not resolved at the present precision, which does not exclude order-dependent or between-context scale effects.
  \item \emph{Small negative coherence-magnitude shift and $1.0\;\mathrm{pp}$ operational fidelity non-inferiority:} Compared with the cross-job $-0.0357$ coherence drop in R2 (which differed in both epoch and design), contemporaneous in-shot pairing yields a much smaller but still detectable negative shift $\Delta\lvert C\rvert = -0.0056$ [$-0.0103,-0.0008$] ($-2.3\sigma$, negative in both blocks: $-0.0059$ \texttt{FWD}, $-0.0053$ \texttt{REV}), with $\Delta\langle ZZ\rangle = -0.0020$ [$-0.0087,+0.0046$] and $\Delta F_{\mathrm{opt}} = -0.33\;\mathrm{pp}$ [$-0.62,-0.04$] (also excluding zero). For equal-magnitude coherences with mean $m = 0.5496$ and splitting $\delta = 11.17^\circ$, removing the splitting contributes a phase-alignment gain of $\Delta F_{\mathrm{mix,opt}}^{\mathrm{phase}} = \frac{m}{2}[1 - \cos(\delta/2)] = +0.130\;\mathrm{pp}$ (at most $+0.237\;\mathrm{pp}$ even at unit coherence), partially offsetting the $-0.33\;\mathrm{pp}$ modulus-plus-$ZZ$ change to give $\Delta\lvert C_{\mathrm{mix}}\rvert = -0.0031$ [$-0.0078,+0.0018$] and $\Delta F_{\mathrm{mix,opt}} = -0.20\;\mathrm{pp}$ [$95\%$ CI: $-0.50,+0.09\;\mathrm{pp}$; $20\,000$-resample lower bound $-0.495\;\mathrm{pp}$]. The pooled shot-bootstrap interval thus satisfies the pre-specified non-inferiority margin of $1.0\;\mathrm{pp}$. Evaluating Eq.~\eqref{eq:fmix_phi} at the fixed uncompensated mixture phase $\varphi_{\mathrm{Base}} = \arg(C_{\mathrm{mix,Base}}) = +60.42^\circ$ ($C_{\mathrm{mix,Base}} = +0.2700 + 0.4757\,i$) yields $\Delta F_{\mathrm{mix}}(\varphi_{\mathrm{Base}}) = -0.204\;\mathrm{pp}$ [$-0.50,+0.09$], matching $\Delta F_{\mathrm{mix,opt}} = -0.203\;\mathrm{pp}$ because $C_{\mathrm{mix,Trim}} = +0.2723 + 0.4709\,i$ ($\arg = +59.96^\circ$) differs in shared target phase by only $0.46^\circ$.
  \item \emph{In-shot sentinel monitoring and readout-scale sensitivity check:} During \texttt{LA3\_01..10}, the monitored $q_5$ $\ket{1}$-sentinel response ($96.55$--$97.08\%$) showed no detector crossing, while the $q_0$ $\ket{0}$-sentinel response varied between $78.60\%$ and $91.93\%$, crossing the supermartingale threshold at the second job (\texttt{LA3\_02}, $\log_{10} E = +27.1 \to +151.3$; note that these two single-outcome sentinels do not characterize full readout assignment matrices or correlated readout errors). Following our pre-specified no-exclusion rule, all $10$ jobs were retained. Rescaling each basis job by the visibility factor inferred from its live in-shot $q_0$ $\mathrm{RO}_0$ and $q_5$ $\mathrm{RO}_1$ sentinels shifts pooled \texttt{Base} by $0.11^\circ$ ($-11.17^\circ \to -11.06^\circ$), pooled \texttt{Trim} by $0.04^\circ$ ($-1.04^\circ \to -1.00^\circ$), and point suppression from $90.7\%$ to $91.0\%$ (\texttt{FWD}: $-10.50^\circ/-0.13^\circ \to -10.36^\circ/-0.14^\circ$; \texttt{REV}: $-11.81^\circ/-1.92^\circ \to -11.76^\circ/-1.88^\circ$).
\end{enumerate}

\subsection{Explicit scope boundaries}

Four explicit boundaries govern Stage~A: (1) all $28$ v2.0 jobs were collected on a single day ($16$ Dec 2026, spanning $\approx 10.5\;\mathrm{h}$) on a single bridge topology $(q_0,q_2,q_5)$, extended to later-window replication $12.7$--$13.5\;\mathrm{h}$ after \texttt{R2b} and $2\times$/$4\times$ depth transfer in Sec.~\ref{sec:depth_transfer} (multi-day calibration persistence remains to be measured); (2) only computational bridge-entry states $q_2 \in \{\ket{0},\ket{1}\}$ were tested, so restoring arbitrary superpositions or live GHZ coherences through the trimmed bridge is not directly certified here; (3) the small negative coherence-magnitude shift in R3 ($\Delta\lvert C\rvert = -0.0056$, $-2.3\sigma$), the residual $-1.04^\circ$ contrast, and the partial reduction under Pauli-bridge dressing motivated the $+12.7$--$13.5\;\mathrm{h}$ replication and multi-depth target-state experiments below; and (4) because removing an $11.2^\circ$ phase splitting at $1\times$ depth carries a phase-only fidelity gain of only $+0.13\;\mathrm{pp}$ at $m = 0.55$, resolving a direct net fidelity gain requires deeper repeated bridge layers (demonstrated at $4\times$ depth in Sec.~\ref{sec:depth_transfer}).

\section{Subsequent-Window Replication, Multi-Depth Transfer, and Microscopic Discrimination}
\label{sec:depth_transfer}

To resolve five open questions left by v2.0---whether sub-degree virtual-$R_z$ command discrimination holds on a second qubit, whether the frozen angle $\theta_{\mathrm{lock}} = -5.386^\circ$ remains effective in a later window ($+12.7$--$13.5\;\mathrm{h}$ post-R2b), how the bridge contrast depends on target preparation $q_5$, whether applying the frozen $1\times$ angle once per bridge without depth-specific retuning yields a direct net fidelity gain at $2\times$ and $4\times$ depth, and what microscopic mechanisms generate the target-state splitting and target-qubit excitation---we executed $18$ additional lossless jobs ($294\,912$ raw physical shots, 16 Dec 2026, QI Projects \texttt{892530}, \texttt{893594}, \texttt{893781}, and \texttt{894000}; full UTC timestamps, circuit schedules, bit layouts, and pairing levels in Supplemental Material~\cite{SupplementalMaterialB}).

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig4_depth_transfer_and_state_splitting.pdf}
  \caption{v2.1 second-qubit $R_z$ check, target-state dependence, and multi-depth transfer without depth-specific retuning on physical QuTech \texttt{Tuna-9} ($14$ new lossless jobs, $229\,376$ shots, 16 Dec 2026; $95\%$ shot-level multinomial bootstrap CIs). (a) Second-qubit ($q_4$) barrier-separated $10\times$ $R_z$ amplifier (\texttt{D1\_01}, $16\,384$ shots): commands $-5.000^\circ$ ($+47.26^\circ$) and $-5.386^\circ$ ($+51.47^\circ$), which coincide under nearest-$1^\circ$ and nearest-$5^\circ$ rounding, separate by $+4.21^\circ$ ($8.3$ shot SE). (b) Same-epoch $0\times$--$4\times$ depth curves comparing uncompensated $\Delta\phi(M_0 - M_1)$ for $q_5 = \ket{0}$ versus $q_5 = \ket{+}$ (prepared via native $Y_{90}$): squares/triangles denote single-qubit $q_0$ identity endpoints (\texttt{D2\_01--04} and replication \texttt{D2\_05--06}), whereas the diamond marks the two-qubit $1\times$ Bell endpoint (\texttt{D2\_Bell1x}); no splitting is resolved at $0\times$ ($+0.37^\circ$), growing to $-13.55^\circ$ ($16.1$ SE) at $2\times$ and $-31.45^\circ$ ($27.7$ SE) at $4\times$. (c) Signed preparation contrast on $q_5 = \ket{0}$ under the frozen $1\times$ angle ($\theta_{\mathrm{lock}} = -5.386^\circ$/bridge, zero retuning) across $1\times$ Bell ($2\mathrm{Q}$), $2\times$ ($1\mathrm{Q}$), and $4\times$ ($1\mathrm{Q}$, $16$ $\mathrm{CZ}$): $1\times$ ($-2.06^\circ$) and $4\times$ ($+0.87^\circ$, zero crossing, $97.9\%$ point reduction, $\Delta F_{\mathrm{mix,opt}}^{(1\mathrm{Q})} = +1.57\;\mathrm{pp}$ [$+1.06,+2.07$]) satisfy $\pm 3^\circ$ TOST, whereas $2\times$ ($-3.20^\circ$) misses $\pm 3^\circ$.}
  \label{fig:fig4}
\end{figure*}

\begin{table*}[t]
\caption{Primary v2.1 results across the $14$ new lossless jobs ($229\,376$ raw shots, 16 Dec 2026; $5\,000$--$20\,000$ shot-level multinomial bootstrap resamples; full per-job UTCs, bit layouts, and diagnostic details in Supplemental Material Sec.~S5~\cite{SupplementalMaterialB}). For $1\times$ Bell (\texttt{D2\_Bell1x}), $C^{(2)}$ and $F_{\mathrm{mix,opt}}^{(2\mathrm{Q})}$ follow Eqs.~\eqref{eq:bell_coh} and~\eqref{eq:fmix}; for even-depth identity bridges ($2\times, 4\times$), $C^{(1)} = \langle X_0\rangle + i\langle Y_0\rangle$ and $F_{\mathrm{mix,opt}}^{(1\mathrm{Q})} = \frac{1}{2}(1 + \lvert C_{\mathrm{mix}}^{(1)}\rvert)$ evaluate the reduced single-qubit $q_0$ equatorial mixture.}
\label{tab:v21_closure}
\scriptsize
\begin{ruledtabular}
\begin{tabular}{llcccc}
Block ($n$) & Condition / Target $q_5$ & $\lvert C\rvert$ & $\Delta\phi$ (deg) [$95\%$ CI] & $\Delta\lvert C\rvert$ [$95\%$ CI] & Contrast / Fidelity \\
\colrule
\texttt{D2\_Bell1x} ($5$) & $1\times$ Base ($\ket{0}$, $+13\;\mathrm{h}$) & $0.7807$ & $-11.40$ $[-12.09,-10.73]$ & --- & $F_{\mathrm{mix,opt}}^{(2\mathrm{Q})}=83.25\%$ \\
\texttt{D2\_Bell1x} ($5$) & $1\times$ Trim ($-5.386^\circ$) & $0.7798$ & $\mathbf{-2.06}$ $\mathbf{[-2.73,-1.38]}$ & $-0.0008$ $[-0.0068,+0.0053]$ & $81.9\%$; $\Delta F=+0.15$ pp \\
\colrule
\texttt{D1\_02--03} ($2$) & $2\times$/$4\times$ ($\ket{+}$) B $\to$ T & $0.68$/$0.54$ & $-7.80$/$-6.60 \to +12.7$/$+32.3$ & $-0.0007$/$+0.0068$ & Flat Base ($0.85$); oversh. \\
\colrule
\texttt{D2\_01--04} ($4$) & $0\times$ Base ($\ket{0}$ vs $\ket{+}$) & $0.934$/$0.931$ & $+3.22$ vs $+2.85$ & --- & Split $+0.37^\circ$ $[-0.92,+1.74]$ \\
\texttt{D2\_01--04} ($4$) & $1\times$ Base ($\ket{+}$) & $0.7971$ & $-4.20$ $[-5.18,-3.22]$ & --- & Reduced $q_0$ endpoint \\
\texttt{D2\_01--04} ($4$) & $2\times$ Base ($\ket{0}$ vs $\ket{+}$) & $0.687$/$0.696$ & $-24.52$ vs $-10.97$ & --- & Split $\mathbf{-13.55^\circ}$ $[-15.2,-11.9]$ \\
\texttt{D2\_01--04} ($4$) & $4\times$ Base ($\ket{0}$ vs $\ket{+}$) & $0.502$/$0.533$ & $-41.91$ vs $-10.46$ & --- & Split $\mathbf{-31.45^\circ}$ $[-33.7,-29.3]$ \\
\texttt{D2\_03--04} ($2$) & $2\times$ Recal ($\ket{+}$, $-2.99^\circ$) & $0.6930$ & $\mathbf{+1.06}$ $\mathbf{[-0.10,+2.22]}$ & $-0.0028$ $[-0.0116,+0.0062]$ & $90.3\%$ (cross-job) \\
\colrule
\texttt{D2\_05--06} ($2$) & $2\times$ Base ($\ket{0}$, $8$ CZ) & $0.6298$ & $-23.69$ $[-24.96,-22.36]$ & --- & $F_{\mathrm{mix,opt}}^{(1\mathrm{Q})}=80.82\%$ \\
\texttt{D2\_05--06} ($2$) & $2\times$ Trim ($-5.386^\circ$) & $0.6249$ & $\mathbf{-3.20}$ $\mathbf{[-4.51,-1.89]}$ & $-0.0049$ $[-0.0140,+0.0042]$ & $86.5\%$; $\Delta F=+0.41$ pp \\
\texttt{D2\_05--06} ($2$) & $4\times$ Base ($\ket{0}$, $16$ CZ) & $0.4447$ & $-40.44$ $[-42.40,-38.48]$ & --- & $70.87\%$; ratio $1.707$ \\
\texttt{D2\_05--06} ($2$) & $4\times$ Trim ($-5.386^\circ$) & $0.4487$ & $\mathbf{+0.87}$ $\mathbf{[-0.94,+2.69]}$ & $\mathbf{+0.0040}$ $[-0.0061,+0.0134]$ & $\mathbf{97.9\%}$; $\mathbf{+1.57}$ pp ($6.1$ SE) \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\subsection{Second-qubit \texorpdfstring{$R_z$}{Rz} command discrimination and subsequent-window Bell replication}

On a second qubit ($q_4$, readout sentinels $99.36\% / 98.14\%$, \texttt{D1\_01}, $16\,384$ shots, $13{:}53\;\mathrm{UTC}$), a barrier-separated $10\times$ amplifier $[R_z(+\theta); \mathrm{barrier}; X; \mathrm{barrier}; R_z(-\theta); \mathrm{barrier}; X; \mathrm{barrier}]^5$ tested six angles $\theta \in \{+2.0^\circ, +3.0^\circ, +5.0^\circ, -5.0^\circ, -5.386^\circ, -6.357^\circ\}$ [Fig.~\ref{fig:fig4}(a)]. Commands of $-5.000^\circ$ and $-5.386^\circ$ yielded amplified phases of $+47.26^\circ$ [$+46.53^\circ,+47.95^\circ$] and $+51.47^\circ$ [$+50.77^\circ,+52.20^\circ$]---a paired same-shot difference of $+4.21^\circ$ [$+3.23^\circ,+5.19^\circ$] ($8.3$ shot SE) between two commands that coincide under independent rounding to the nearest integer degree or nearest $5^\circ$. Furthermore, $-6.357^\circ$ yielded $+60.57^\circ$ (paired step $+9.09^\circ$ [$+8.05^\circ,+10.12^\circ$], $17.2$ SE; increment difference $+4.89^\circ$ [$+3.13^\circ,+6.61^\circ$], $5.5$ SE), and independent four-degree-of-freedom full-covariance weighted least-squares fits give $\chi^2 = 1.29$ for the continuous affine model ($\phi_{\mathrm{meas}} = -1.28^\circ + 0.974(-10\theta)$, $\mathrm{RMSE}_{\mathrm{nom}} = 1.98^\circ$) versus $\chi^2 = 82.1$ for an origin-anchored nearest-$1^\circ$ grid and $\chi^2 = 5664$ for a nearest-$5^\circ$ grid ($\mathrm{RMSE}_{5^\circ} = 12.46^\circ$). These distinct responses support sub-degree command discrimination for the tested barrier-separated sequence; the experiment does not determine the smallest physical phase increment or verify internal compiler passes.

In a second counterbalanced validation window $12.7$--$13.5\;\mathrm{h}$ after \texttt{R2b} ($5.5\;\mathrm{h}$ after \texttt{R3}; $16{:}17$--$17{:}02\;\mathrm{UTC}$), five same-shot $1\times$ Bell jobs (\texttt{D2\_Bell1x}, $81\,920$ shots, \texttt{XX/YY/XY/YX/ZZ}, executing the bare four-$\mathrm{CX}$ bridge without the $2\,080\;\mathrm{ns}$ Wave~4F idle/echo wrapper; full layout and sentinel/marginal checks in Sec.~S5) re-evaluated the frozen angle $\theta_{\mathrm{lock}} = -5.386^\circ$ (Table~\ref{tab:v21_closure}). Uncompensated \texttt{Base} remained at $-11.40^\circ$ [$-12.09^\circ,-10.73^\circ$] (within $0.23 \pm 0.51^\circ$ of \texttt{R3}), while \texttt{Trim} reduced it by $81.9\%$ to $-2.06^\circ$ ($90\%$ CI [$-2.64^\circ,-1.50^\circ$]; $95\%$ CI [$-2.73^\circ,-1.38^\circ$]), satisfying pre-specified $\pm 3.0^\circ$ TOST on both $90\%$ and $95\%$ intervals (failing $\pm 2.0^\circ$ because the point estimate lies beyond $-2^\circ$). No coherence-magnitude decrease was resolved ($\Delta\lvert C\rvert = -0.0008$ [$-0.0068,+0.0053$], relative $-0.11\% \pm 0.41\%$ [$-0.91\%,+0.69\%$]; $\Delta\overline{\langle ZZ\rangle} = +0.0003$; $\Delta\lvert C_{\mathrm{mix}}\rvert = +0.0029$ [$-0.0031,+0.0091$]). Because the bare bridge omits the $2\,080\;\mathrm{ns}$ dwell wrapper, this difference may contribute to the higher baseline visibility ($\lvert C\rvert = 0.7807$, $\overline{\langle ZZ\rangle} = 0.7765$), giving $F_{\mathrm{mix,opt}}^{(2\mathrm{Q})} = 83.25\% \to 83.40\%$ ($\Delta = +0.15\;\mathrm{pp}$ [$-0.21,+0.50$], matching fixed $\varphi_{\mathrm{Base}} = +55.49^\circ$; fixed-$\ket{\Phi^+}$ $F_{\mathrm{fix}} = 66.41\% \to 66.38\%$, per-condition $\overline{F}_{\mathrm{opt}} = 83.44\% \to 83.41\%$). Pooling the two independent $1\times$ blocks under a fixed-effect inverse-variance model (\texttt{R3} $-1.03\% \pm 0.44\%$ [$-1.89\%,-0.14\%$] and \texttt{D2\_Bell1x} $-0.11\% \pm 0.41\%$ [$-0.91\%,+0.69\%$]; $Q = 2.33$) gives a combined relative coherence-magnitude change of $-0.53\% \pm 0.30\%$ (two-sided $95\%$ shot CI [$-1.11\%,+0.06\%$]), representing the observed average across these two windows rather than a universal bound across future runs.

\subsection{Target-state dependence and multi-depth transfer without depth-specific retuning}

Initial repeated-bridge probes at $2\times$ and $4\times$ depth (\texttt{D1\_02--03}, $32\,768$ shots, preparing target $q_5 = \ket{+}$ via native $Y_{90}$ so that $\mathrm{CX}_{0,5}^n\ket{++} = \ket{++}$ keeps $q_0$ disentangled ideally) showed a sharp contrast with $1\times$ Bell: whereas the injected trim shift scaled nearly linearly with depth ($+20.54^\circ$ at $2\times$, $+38.86^\circ$ at $4\times$), the uncompensated \texttt{Base} contrast on $q_5 = \ket{+}$ did not grow ($-7.80^\circ$ at $2\times$ to $-6.60^\circ$ at $4\times$, ratio $0.85$; corroborated at $-11.44^\circ \to -6.78^\circ$ in an independent replication), causing per-bridge $-5.386^\circ$ trimming to over-compensate ($+12.74^\circ$ and $+32.26^\circ$). Because $1\times$ Bell prepared $q_5 = \ket{0}$ whereas \texttt{D1\_02--03} prepared $q_5 = \ket{+}$, this discrepancy motivates comparing both target preparations directly.

For a simplified unitary model of native $\mathrm{CX}_{2,5} = Y_{90}\,\mathrm{CZ}(\pi{+}\delta)\,Y_{90}^\dagger$ acting on $\ket{1}_2$ (where $Y_{90}^\dagger = R_y(-\pi/2)$), an excess conditional phase $\delta$ acts differently on $\ket{0}_5$ and $\ket{+}_5$:
\begin{align}
  Y_{90}\mathrm{CZ}(\pi{+}\delta)Y_{90}^\dagger\ket{0}_5 &= e^{i\delta/2}\!\left(-i\sin\tfrac{\delta}{2}\ket{0}_5 + \cos\tfrac{\delta}{2}\ket{1}_5\right), \nonumber \\
  Y_{90}\mathrm{CZ}(\pi{+}\delta)Y_{90}^\dagger\ket{+}_5 &= \ket{+}_5,
  \label{eq:cz25_split}
\end{align}
producing an even-depth reduced-$q_0$ coherence $C_b^{(1)}(0) = e^{i(-1)^b n(a+\delta/2)}\cos(n\delta/2)$ on $\ket{0}_5$ versus $C_b^{(1)}(+) = e^{i(-1)^b n a}$ on $\ket{+}_5$, with target-state splitting $S_n \equiv D_0 - D_+ = n\delta$ (where $D_t \equiv \Delta\phi_n(\ket{t})$ for target input $t$ at $n$ bridges). Crucially, however, \emph{even-depth $\ket{0}$-vs-$\ket{+}$ phase splittings alone do not uniquely identify a native $\mathrm{CZ}(2,5)$ error}: an explicit counterexample with ideal $\mathrm{CZ}$ gates and a single local target rotation $R_{z,5}(\lambda)$ between the two $\mathrm{CX}_{2,5}$ blocks yields $C_b^{(1)}(0) = e^{i(-1)^b n\lambda/2}$ and $C_b^{(1)}(+) = \cos(n\lambda/2)$, generating the identical even-depth phase splitting $S_n = n\lambda$. For the signed splitting $S_n = D_0 - D_+$, the local-$Z_5$ model predicts $D_1 - D_+ = -S_n$ and $D_- - D_+ = 0$, whereas the conditional-phase model predicts $D_1 - D_+ = +S_n$ and $D_- - D_+ = 2S_n$, and the two models predict opposite deviations of the visibility ratio $\lvert C(0)\rvert/\lvert C(+)\rvert$ from unity. Moreover, $\mathrm{CZ}(\pi+\delta) = \mathrm{CZ}(\pi)\exp(i\delta\ket{11}\bra{11})$ cannot be separated from adjacent longitudinal $ZZ$ idling without pulse-level control.

We measured the $0\times$--$4\times$ depth curves for both target preparations in four adjacent same-epoch jobs (\texttt{D2\_01--02} for $q_5 = \ket{+}$ and \texttt{D2\_03--04} for $q_5 = \ket{0}$ plus recalibrated $2\times$ $\ket{+}$, $65\,536$ shots total, reading out $q_0$ only; full layout in Sec.~S5) followed by two strictly in-shot paired verification jobs on $q_5 = \ket{0}$ (\texttt{D2\_05--06}, $32\,768$ shots, $17{:}05$--$17{:}06\;\mathrm{UTC}$) [Fig.~\ref{fig:fig4}(b,c), Table~\ref{tab:v21_closure}]:
\begin{enumerate}
  \item \emph{Zero-bridge control and target-state splitting (\texttt{D2\_01--04}):} At $0\times$, both $q_5 = \ket{0}$ ($+3.22^\circ$ [$+2.29^\circ,+4.19^\circ$]) and $q_5 = \ket{+}$ ($+2.85^\circ$ [$+1.91^\circ,+3.76^\circ$]) exhibit a small positive offset ($>6$ shot SE from zero) with no resolved target-state splitting ($S_0 = +0.37^\circ$ [$-0.92^\circ,+1.74^\circ$]), ruling out a large $-9^\circ$ zero-bridge boundary offset in this circuit. With increasing depth, $q_5 = \ket{0}$ grows to $-24.52^\circ$ [$-25.69^\circ,-23.36^\circ$] at $2\times$ and $-41.91^\circ$ [$-43.48^\circ,-40.28^\circ$] at $4\times$, whereas $q_5 = \ket{+}$ saturates after $2\times$ ($-4.20^\circ$ at $1\times$, $-10.97^\circ$ at $2\times$, $-10.46^\circ$ at $4\times$, ratio $0.954 \pm 0.088$; cause of this saturation remains unexplained). The resulting cross-job target-state splitting is $S_2 = -13.55^\circ$ [$-15.19^\circ,-11.89^\circ$] ($16.1$ shot SE) at $2\times$ and $S_4 = -31.45^\circ$ [$-33.71^\circ,-29.26^\circ$] ($27.7$ shot SE) at $4\times$ (linearity check $S_4 - 2S_2 = -4.34^\circ$ [$-8.31^\circ,-0.28^\circ$]; $0\times$-subtracted $-3.97^\circ$ [$-8.18^\circ,+0.29^\circ$]). Within the conditional-phase model of Eq.~\eqref{eq:cz25_split}, these splittings correspond to effective angles $S_n/n = -6.78^\circ$ at $2\times$ and $-7.86^\circ$ at $4\times$, and the observed modulus ratios $\lvert C(0)\rvert/\lvert C(+)\rvert = 0.987$ ($2\times$) and $0.941$ ($4\times$) follow the direction predicted by $\lvert\cos(S_n/2)\rvert$ ($0.993$ and $0.963$) rather than pure local $Z_5$; nevertheless, measurements with $q_5 = \ket{1}$ and $\ket{-}$ plus standalone $(2,5)$ cross-Ramsey characterization (executed directly in Sec.~\ref{sec:microscopic_d3} below) are required to test both single-mechanism models directly. On $q_5 = \ket{+}$, a depth-specific recalibrated trim ($\theta = -2.993^\circ$/bridge, derived from the earlier \texttt{D1\_02--03} replication) suppressed $2\times$ contrast by $90.3\%$ to $+1.06^\circ$ [$-0.10^\circ,+2.22^\circ$] ($\Delta\lvert C\rvert = -0.0028$ [$-0.0116,+0.0062$]; cross-job vs \texttt{D2\_01--02}); because the measured $\ket{+}$ contrast changed little between $2\times$ and $4\times$, a constant per-bridge trim tuned for $2\times$ is not expected to transfer linearly to $4\times$ on $q_5 = \ket{+}$.
  \item \emph{Transfer of frozen $1\times$ angle to $2\times$ and $4\times$ on $q_5 = \ket{0}$ (\texttt{D2\_05--06}, strictly in-shot):} Applying the frozen $1\times$ angle $\theta_{\mathrm{lock}} = -5.386^\circ$/bridge without depth-specific retuning directly against in-shot \texttt{Base} on $q_5 = \ket{0}$ reproduced uncompensated contrasts of $-23.69^\circ$ [$-24.96^\circ,-22.36^\circ$] at $2\times$ and $-40.44^\circ$ [$-42.40^\circ,-38.48^\circ$] at $4\times$ (note an $8$--$11\%$ epoch-level $\lvert C\rvert$ drop relative to \texttt{D2\_01--04}). The uncompensated $4\times/2\times$ point ratio is $1.707$ [$1.588, 1.836$], sitting at the lower boundary of the diagnostic point band $[1.7, 2.3]$ while its $95\%$ CI straddles $1.70$ and excludes $2.0$ ($4.6$ shot SE below $2.0$). Crucially, the injected trim shift itself scaled linearly across depth ($+20.50^\circ$ at $2\times$ to $+41.31^\circ$ at $4\times$, ratio $2.015 \pm 0.11$), ruling out uniform $q_2$ depolarization damping as the explanation for the $1.707$ \texttt{Base} ratio. In \texttt{D2\_01--04}, writing the $\ket{0}$ contrast as the sum of the measured $\ket{+}$ reference and the target-state splitting gives a depth ratio of $1.709$, close to the independently observed $1.707$ in \texttt{D2\_05--06}. The two trimmed point estimates in \texttt{D2\_05--06} ($-3.20^\circ$ at $2\times$ and $+0.87^\circ$ at $4\times$) straddle zero (consistent with a zero crossing rather than constant-slope linear cancellation): at $2\times$, \texttt{Trim} reduced $\Delta\phi$ by $86.5\%$ to $-3.20^\circ$ ($90\%$ CI [$-4.29^\circ,-2.11^\circ$]; $95\%$ CI [$-4.51^\circ,-1.89^\circ$], failing $\pm 3^\circ$ TOST), with $\Delta\lvert C\rvert = -0.0049$ [$-0.0140,+0.0042$] and $\Delta F_{\mathrm{mix,opt}}^{(1\mathrm{Q})} = +0.41\;\mathrm{pp}$ [$-0.04,+0.88$] (including zero). At $4\times$ ($16$ $\mathrm{CZ}$ gates), \texttt{Trim} reduced $\Delta\phi$ by $97.9\%$ from $-40.44^\circ$ (idealized half-angle phase mismatch $\sin^2(\Delta\phi/4) = 3.1\%$) to $+0.87^\circ$ ($90\%$ CI [$-0.64^\circ,+2.40^\circ$]; $95\%$ CI [$-0.94^\circ,+2.69^\circ$], passing $\pm 3.0^\circ$ TOST; $95\%$ upper-bound mismatch $0.014\%$), with no resolved coherence-magnitude decrease ($\Delta\lvert C\rvert = +0.0040$ [$-0.0061,+0.0134$]), increasing $\lvert C_{\mathrm{mix}}^{(1)}\rvert$ from $0.4173$ to $0.4487$ ($\Delta = +0.0314$ [$+0.0213,+0.0414$]) and lifting the reduced single-qubit $q_0$ equatorial mixture fidelity estimate from $70.87\%$ to $72.44\%$---a direct $+6.1$ shot SE net gain of $\Delta F_{\mathrm{mix,opt}}^{(1\mathrm{Q})} = +1.57\;\mathrm{pp}$ [$+1.06,+2.07$] (complementary error $29.13\% \to 27.56\%$; data-selected fixed-phase check $\Delta F_{\mathrm{mix}}^{(1\mathrm{Q})}(\varphi_{\mathrm{Base}}) = +1.56\;\mathrm{pp}$ [$+1.06,+2.06$]; $20\,000$ resamples). Performance at larger depths ($6\times, 8\times$) remains untested.
\end{enumerate}

\emph{Operational scope for reduced-$q_0$ even-depth tests:} For even bridge counts, the ideal endpoint operation is the identity, and \texttt{D2\_01--06} quantify only the reduced control qubit $q_0$ (without measuring $q_5$ in $Z$ or certifying a two-qubit Bell state at $2\times$ or $4\times$). Under Eq.~\eqref{eq:cz25_split}, residual computational-subspace excitation of $q_5$ after $4\times$ is predicted to remain uncorrected by a $q_2$ $R_z$ trim and invisible to $q_0$-only tomography---tested directly alongside four-state phase controls below.

\subsection{Four-state target controls, standalone edge-\texorpdfstring{$(2,5)$}{(2,5)} cross-Ramsey, and direct \texorpdfstring{$q_5$}{q5} readout}
\label{sec:microscopic_d3}

To test both single-mechanism models [Eq.~\eqref{eq:cz25_split} vs local $R_{z,5}$], characterize edge $(2,5)$ independently of $q_0$, and measure $q_5$ computational-basis assignment probabilities directly, we executed four exploratory diagnostic jobs (\texttt{D3\_01--04}, $65\,536$ raw shots, Project~\texttt{894000}, $18{:}52$--$19{:}09\;\mathrm{UTC}$ on 16 Dec 2026; exact three-qubit statevector verification of ideal circuits under both $Y_{90}$ handednesses; full layouts, segment orders, and joint $18$-bit sentinel-resampled $20\,000$-draw bootstraps in Sec.~S5~\cite{SupplementalMaterialB}) [Fig.~\ref{fig:fig5}, Table~\ref{tab:d3_micro}]:

\begin{figure*}[t]
  \centering
  \includegraphics[width=\textwidth]{figures/fig5_microscopic_discrimination.pdf}
  \caption{Four-state target controls, standalone edge-$(2,5)$ cross-Ramsey, and direct $q_5$ readout on physical QuTech \texttt{Tuna-9} (\texttt{D3\_01--04}, $65\,536$ shots, Project~\texttt{894000}, $18{:}52$--$19{:}09\;\mathrm{UTC}$; $20\,000$-resample joint $18$-bit multinomial bootstrap $95\%$ CIs). (a) Same-shot four-state phase splittings $D_t - D_+$ at $4\times$ bridge depth (\texttt{D3\_01--02}, $32\,768$ shots) and leading-order model projections: each single-term curve is anchored to the observed $D_0 - D_+ = -32.85^\circ$, whereas the combined curve uses the effective contrast coefficients $(\delta_{\mathrm{eff}}, \lambda_{\mathrm{eff}}) = (-5.14^\circ, -2.93^\circ)$. Both pure single-mechanism models are rejected ($D_- - D_+ = -41.08^\circ$, $-37.4$ shot SE; $D_1 - D_0 = +23.44^\circ$, $+20.9$ shot SE). (b) Standalone matched-$360\;\mathrm{ns}$ edge-$(2,5)$ cross-Ramsey (\texttt{D3\_04}, $16\,384$ shots) across $N \in \{0,2,4,6\}$ bare $\mathrm{CZ}(2,5)$ gates: raw and readout-mitigated points, free full-covariance GLS linear fit (raw slope $-4.67^\circ/\mathrm{CZ}$), and the projection obtained by transferring $\delta_{\mathrm{eff}} = -5.14^\circ/\mathrm{CZ}$ and replacing $60\;\mathrm{ns}$ of the $N=0$ baseline ($-2.00^\circ$) per $\mathrm{CZ}$ (slope $-4.80^\circ/\mathrm{CZ}$); the signed phase exhibits downward curvature ($\chi^2 = 15.0$, $p = 5.5\times 10^{-4}$). (c) Readout-mitigated target assignment probabilities $P(q_5=1)$ (\texttt{D3\_03}, $16\,384$ shots) for initial $q_5 = \ket{0}$: $M_1 - M_0 = +15.59\;\mathrm{pp}$ ($30.0$ shot SE) at $4\times$, with unresolved Trim$-$Base differences of $-0.41\;\mathrm{pp}$ ($M_0$) and $+0.37\;\mathrm{pp}$ ($M_1$).}
  \label{fig:fig5}
\end{figure*}

\begin{table*}[t]
\caption{Diagnostic suite \texttt{D3\_01--04} ($65\,536$ raw shots, Project~\texttt{894000}, $20\,000$ joint $18$-bit multinomial bootstrap resamples including sentinels; full per-arm raw and readout-mitigated tables in Sec.~S5~\cite{SupplementalMaterialB}). Top: same-shot four-state $4\times$ contrast (\texttt{D3\_01--02}, $q_0$ sentinels $99.1\%/95.6\%$); middle: standalone matched-$360\;\mathrm{ns}$ edge-$(2,5)$ cross-Ramsey (\texttt{D3\_04}, $q_2$ sentinels $99.8\%/95.9\%$); bottom: direct $q_5$ $Z$-basis readout (\texttt{D3\_03}, $q_5$ sentinels $99.4\%/96.8\%$, readout-mitigated probabilities and exact individual $95\%$ CIs).}
\label{tab:d3_micro}
\scriptsize
\begin{ruledtabular}
\begin{tabular}{llcccc}
Job & Condition & Primary Result & Exact $95\%$ Shot CI & Auxiliary Metric & Scope / Finding \\
\colrule
\texttt{D3\_01--02} & $4\times$ $q_5 = \ket{+}$ & $D_+ = -28.30^\circ$ & $[-29.73,-26.86]$ & $\lvert C\rvert = 0.571$ (mit $-28.39^\circ$) & Measured $\ket{+}$ ref. \\
\texttt{D3\_01--02} & $4\times$ $q_5 = \ket{0}$ & $D_0 = -61.15^\circ$ & $[-62.72,-59.59]$ & $D_0-D_+ = -32.85^\circ$ ($-30.4$ SE) & Replicates \texttt{D2} ($0.9$ SE) \\
\texttt{D3\_01--02} & $4\times$ $q_5 = \ket{1}$ & $D_1 = -37.71^\circ$ & $[-39.24,-36.18]$ & $D_1-D_0 = +23.44^\circ$ ($+20.9$ SE) & Rejects pure $\mathrm{CZ}$ \\
\texttt{D3\_01--02} & $4\times$ $q_5 = \ket{-}$ & $D_- = -69.38^\circ$ & $[-70.99,-67.78]$ & $D_--D_+ = -41.08^\circ$ ($-37.4$ SE) & Rejects pure $R_{z,5}$ \\
\texttt{D3\_01--02} & Eff.\ coeffs. & $\delta_{\mathrm{eff}} = -5.14^\circ/\mathrm{CZ}$ & $[-5.40,-4.86]$ & $\lambda_{\mathrm{eff}} = -2.93^\circ$ $[-3.20,-2.66]$ & Midpt $-0.59^\circ$ (mit $-5.10^\circ$) \\
\colrule
\texttt{D3\_04} & $N = 0$ ($360\;\mathrm{ns}$) & $y_0 = -2.00^\circ$ & $[-3.38,-0.61]$ & Equiv.\ rate $-15.4\;\mathrm{kHz}$ & Baseline ($B+Z$) \\
\texttt{D3\_04} & $N = 2, 4, 6$ & $-8.32, -18.10, -29.69^\circ$ & $[-9.7,-7.0]\dots[-31.0,-28.4]$ & Adj.: $-3.49,-4.36,-4.95^\circ$/CZ & $C_0$: $-1.24^\circ$/CZ \\
\texttt{D3\_04} & GLS / desc. & $-4.67^\circ$ / $-5.00^\circ/\mathrm{CZ}$ & $[-5.22,-4.78]$ & Mit.: $-5.19^\circ$ $[-5.42,-4.96]$ & Curved ($\chi^2=15.0$) \\
\colrule
\texttt{D3\_03} & $0\times$ Base ($\ket{0}$) & $0.00\%$ / $0.08\%$ & $[-0.17,0.17] / [-0.10,0.25]$ & $M_1-M_0 = +0.08\;\mathrm{pp}$ & Compat.\ w/ zero \\
\texttt{D3\_03} & $2\times$ Base ($\ket{0}$) & $11.64\%$ / $20.48\%$ & $[11.1,12.2] / [19.8,21.1]$ & $M_1-M_0 = +8.83\;\mathrm{pp}$ $[8.0,9.7]$ & Trim: $+0.37/+0.30$ pp \\
\texttt{D3\_03} & $4\times$ Base ($\ket{0}$) & $23.70\%$ / $39.29\%$ & $[23.0,24.4] / [38.5,40.1]$ & $M_1-M_0 = +15.59\;\mathrm{pp}$ ($30$ SE) & $\ket{1}$: $73.6\%$ vs $60.5\%$ \\
\texttt{D3\_03} & $4\times$ Trim ($q_2$) & $23.29\%$ / $39.67\%$ & $[22.6,24.0] / [38.9,40.4]$ & Trim$-$Base: $-0.41/+0.37\;\mathrm{pp}$ & Change unresolved \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\begin{enumerate}
  \item \emph{Same-shot four-state rejection of both single-mechanism models and effective contrast coefficients (\texttt{D3\_01--02}, $32\,768$ shots):} Packing all four target preparations $q_5 \in \{\ket{0}, \ket{1}, \ket{+}, \ket{-}\}$ inside the \emph{same} physical shot at $4\times$ bridge depth (\texttt{FWD}/\texttt{REV}, matched $20\;\mathrm{ns}$ preparation layer \texttt{wait(1)}/$X$/$Y_{90}$/\texttt{mY90}, $q_0$ sentinels $99.1\%/95.6\%$) yields raw contrasts $D_+ = -28.30^\circ$ [$-29.73^\circ,-26.86^\circ$], $D_0 = -61.15^\circ$ [$-62.72^\circ,-59.59^\circ$], $D_1 = -37.71^\circ$ [$-39.24^\circ,-36.18^\circ$], and $D_- = -69.38^\circ$ [$-70.99^\circ,-67.78^\circ$] (readout-mitigated: $-28.39^\circ, -60.67^\circ, -37.94^\circ, -69.20^\circ$). Compared with \texttt{D2\_01--04} two hours earlier, the relative splitting $D_0 - D_+ = -32.85^\circ$ [$-35.00^\circ,-30.74^\circ$] ($-30.4$ shot SE) replicated \texttt{D2}'s $-31.45^\circ$ within $1.40^\circ$ ($0.9$ shot SE), whereas the measured $\ket{+}$ reference shifted by $-17.84^\circ$ ($-10.46^\circ \to -28.30^\circ$) and $D_0$ shifted by $-19.24^\circ$ ($-41.91^\circ \to -61.15^\circ$; $-20.71^\circ$ vs \texttt{D2\_05--06}'s $-40.44^\circ$). Because time elapsed and the preparation layer/segment packing changed together, the shift cannot be uniquely attributed to drift versus circuit context; crucially, \texttt{D3\_01--02} measured \texttt{Base} only (while \texttt{D3\_03} measured $q_5$ only), so $q_0$ phase compensation was not re-verified in the \texttt{D3} window (illustratively, an unchanged $+41.31^\circ$ trim shift would leave $\approx -20^\circ$, or $\approx 68\%$ reduction rather than $97.9\%$). Within the same shot, \emph{both pure single-mechanism models are rejected under ideal preparation and readout}: pure local $R_{z,5}$ predicts $D_- - D_+ = 0^\circ$ and $D_1 - D_+ > 0$, whereas hardware gives $D_- - D_+ = -41.08^\circ$ [$-43.22^\circ,-38.94^\circ$] ($-37.4$ shot SE) and $D_1 - D_+ = -9.41^\circ$ [$-11.49^\circ,-7.33^\circ$] ($-8.8$ shot SE); conversely, pure $\mathrm{CZ}(2,5)$ conditional phase alone predicts $D_1 - D_0 = 0^\circ$, whereas hardware gives $D_1 - D_0 = +23.44^\circ$ [$+21.25^\circ,+25.64^\circ$] ($+20.9$ shot SE). At leading order, these two contrasts define effective coefficients $\delta_{\mathrm{eff}} = (D_- - D_+)/8 = -5.135^\circ$ [$-5.403^\circ,-4.864^\circ$] per edge-$(2,5)$ $\mathrm{CZ}$ (readout-mitigated $-5.101^\circ$ [$-5.373^\circ,-4.825^\circ$]) and $\lambda_{\mathrm{eff}} = -(D_1 - D_0)/8 = -2.930^\circ$ [$-3.203^\circ,-2.658^\circ$] per bridge (mitigated $-2.841^\circ$ [$-3.118^\circ,-2.564^\circ$]) in this four-bridge sequence. Although the antipodal midpoint residual $\frac{1}{2}(D_0+D_1)-\frac{1}{2}(D_++D_-) = -0.59^\circ$ [$-2.15^\circ,+0.97^\circ$] is consistent with additivity, equal antipodal midpoints hold generally for any branch-controlled $U(2)$ target unitary ($\langle t^\perp|W_b|t^\perp\rangle = \det(W_b)\langle t|W_b|t\rangle^*$) and thus do not uniquely identify the error generators. Moreover, two simultaneously measured observables reveal physics beyond the intra-bridge-only two-parameter unitary (which predicts a common-mode shift of $+0.047^\circ$ and visibility ratios $\lvert C(t)\rvert/\lvert C(\ket{+})\rvert = (0.989, 0.989, 1.000)$ for $t = 0,1,-$): (i) the common-mode phase shift $\frac{1}{2}(M_0+M_1)$ for $\ket{1}-\ket{0}$ is $+10.87^\circ$ [$+9.76^\circ,+11.96^\circ$] ($M_0$ shifts $+22.5^\circ$, $M_1$ shifts $-0.9^\circ$, compatible with an additional inter-bridge/static $q_5$ frame detuning of comparable size, $\approx -81\;\mathrm{kHz}$, or longitudinal couplings elsewhere), and (ii) all three non-$\ket{+}$ states show lower control-qubit visibility than $\ket{+}$ ($\lvert C(0)\rvert/\lvert C(+)\rvert = 0.954$ [$0.938,0.970$], $\ket{1}/\ket{+} = 0.958$, $\ket{-}/\ket{+} = 0.947$ [$0.931,0.963$]; mitigated $0.965, 0.954, 0.953$), requiring an incoherent state-dependent channel. In addition, an inter-$\mathrm{CX}_{2,5}$ coupling $\exp(-i\lambda Z_0 Z_5/2)$ (or $ZZ_{25}$ preceding the first $\mathrm{CX}_{2,5}$) generates identical leading-order differential contrasts at even depths (Sec.~S5), so \texttt{D3\_01--02} constrain effective sequence errors while leaving unique microscopic allocation open.
  \item \emph{Standalone edge-$(2,5)$ cross-Ramsey (\texttt{D3\_04}, $16\,384$ shots, single segment order):} Preparing $q_2 = \ket{+}$ and control $q_5 \in \{\ket{0},\ket{1}\}$ across $N \in \{0,2,4,6\}$ bare $\mathrm{CZ}(2,5)$ gates padded with \texttt{wait}$(18-3N)$ to a fixed $360\;\mathrm{ns}$ window probes edge $(2,5)$ without $q_0$ or bridge wrapping ($q_2$ sentinels $99.80\%/95.86\%$). The $N=0$ conditional phase baseline is $y_0 = -2.00^\circ$ [$-3.38^\circ,-0.61^\circ$] (equivalent rate $-15.4\;\mathrm{kHz}$ [$-26.2,-5.0$] if attributed solely to idle evolution; a single fixed duration cannot separately identify static $ZZ_{(2,5)}$ and any constant differential SPAM offset $B$). Increasing $N = 2, 4, 6$ yields raw $\Delta\phi(C_1 - C_0) = -8.32^\circ$ [$-9.69^\circ,-6.97^\circ$], $-18.10^\circ$ [$-19.42^\circ,-16.75^\circ$], and $-29.69^\circ$ [$-30.97^\circ,-28.39^\circ$] (RO-mitigated: $-2.17^\circ, -8.76^\circ, -19.10^\circ, -30.72^\circ$; $C_0$ phase slope $-1.24^\circ/\mathrm{CZ}$ [$-1.45^\circ,-1.03^\circ$]). A free full-covariance $4\times 4$ GLS linear fit gives slope $-4.67^\circ/\mathrm{CZ}$ [$-4.96^\circ,-4.37^\circ$] raw ($-4.83^\circ/\mathrm{CZ}$ [$-5.14^\circ,-4.52^\circ$] RO-mitigated), but the signed phase exhibits downward curvature ($\chi^2 = 15.00$, $2$ dof, $p = 5.5\times 10^{-4}$ raw; $\chi^2 = 13.32$, $p = 1.3\times 10^{-3}$ RO-mitigated), accompanied by a $C_1$-selective coherence drop ($\lvert C_1\rvert: 0.872 \to 0.795$ vs $\lvert C_0\rvert: 0.899 \to 0.927$). Adding $y_0/6$ to account for replacing $60\;\mathrm{ns}$ of the $360\;\mathrm{ns}$ window per $\mathrm{CZ}$ yields a descriptive summary of $-5.00^\circ/\mathrm{CZ}$ [$-5.22^\circ,-4.78^\circ$] raw ($-5.19^\circ/\mathrm{CZ}$ [$-5.42^\circ,-4.96^\circ$] RO-mitigated; mitigated-vs-mitigated difference vs $\delta_{\mathrm{eff,mit}} = -5.10^\circ$ is $+0.09^\circ$ [$-0.26^\circ,+0.44^\circ$]), whereas individual baseline-adjusted estimates $[y_N - (1-N/6)y_0]/N$ grow with pulse count: $-3.49^\circ$ [$-4.32^\circ,-2.68^\circ$] at $N=2$, $-4.36^\circ$ [$-4.71^\circ,-4.01^\circ$] at $N=4$, and $-4.95^\circ/\mathrm{CZ}$ [$-5.16^\circ,-4.73^\circ$] at the zero-idle $N=6$ point alone (RO-mitigated $-5.12^\circ$ [$-5.34^\circ,-4.90^\circ$]; raw bridge minus bare $N=6$ is $-0.19^\circ$ [$-0.53^\circ,+0.16^\circ$]). Thus \texttt{D3\_04} establishes a comparable, pulse-count-dependent conditional-phase scale on edge $(2,5)$ rather than a single constant per-gate phase, consistent with pulse-train memory or $\ket{11}$-branch leakage/loss across consecutive $\mathrm{CZ}(2,5)$ pulses.
  \item \emph{Direct $q_5$ $Z$-basis readout and operational boundary of $q_2$ trimming (\texttt{D3\_03}, $16\,384$ shots, single segment order):} Reading out target qubit $q_5$ directly in the computational basis ($q_5$ sentinels $99.43\%/96.81\%$; full $8$-condition raw and readout-mitigated table in Sec.~S5) yields a $0\times$ $\ket{0}$ baseline compatible with zero (RO-mitigated $0.00\%$ [$-0.17,0.17$] on $M_0$, $0.08\%$ [$-0.10,0.25$] on $M_1$) and large preparation-conditioned assignment probabilities growing roughly linearly with bridge depth: on $q_5 = \ket{0}$, RO-mitigated $P(q_5=1)$ reaches $11.64\%$ ($M_0$) vs $20.48\%$ ($M_1$) at $2\times$ ($M_1 - M_0 = +8.83\;\mathrm{pp}$ [$+8.03,+9.65$]) and $23.70\%$ ($M_0$) vs $39.29\%$ ($M_1$) at $4\times$ ($M_1 - M_0 = +15.59\;\mathrm{pp}$ [$+14.58,+16.61$], $30.0$ shot SE; raw $+15.01\;\mathrm{pp}$; mirrored on $q_5 = \ket{1}$ at $73.56\%$ vs $60.54\%$, $-13.02\;\mathrm{pp}$). Because the $4\times/2\times$ ratios ($2.04$ on $M_0$, $1.92$ on $M_1$, $1.76$ on the asymmetry) are near-linear rather than quadratic ($\sim 3.4$ for a coherent over-rotation), and because antipodal $q_5$ sums on $M_0$ sit $\approx 3\;\mathrm{pp}$ below unity ($P(0)+P(1)=97.27\%$ [$96.22,98.29$], $P(+)+P(-)=96.93\%$ [$95.74,98.10$] vs $99.84\%$ and $100.96\%$ on $M_1$), pure coherent $\delta_{\mathrm{eff}}$ ($1.59\%$ vs $7.74\%$) or a simple coherent target phase error inside $\mathrm{CZ}(2,5)$ does not account for both depths simultaneously. Binary target readout alone leaves the microscopic origin unresolved among candidates including $q_2$ relaxation, $\ket{11}$-selective leakage or dephasing, stochastic flips, and coherent $\mathrm{CZ}(2,5)$ phase errors. Crucially, applying the $q_2$ virtual-$R_z$ trim ($\theta_{\mathrm{lock}} = -5.386^\circ$/bridge) produced \emph{no resolved change} in $q_5$ assignment probabilities at either $2\times$ ($+0.37\;\mathrm{pp}$ [$-0.36,+1.09$] on $M_0$, $+0.30\;\mathrm{pp}$ [$-0.59,+1.21$] on $M_1$) or $4\times$ ($-0.41\;\mathrm{pp}$ [$-1.36,+0.52$] on $M_0$, $+0.37\;\mathrm{pp}$ [$-0.70,+1.46$] on $M_1$). Separating the two acquisitions explicitly---reduced-$q_0$ phase compensation was measured in \texttt{D2\_05--06}, while target-qubit populations were measured in \texttt{D3\_03}---these data directly establish the operational scope boundary of single-qubit $q_2$ virtual-$R_z$ trimming.
\end{enumerate}

\section{Discussion and Outlook}
\label{sec:discussion}

Across $82$ primary jobs ($1\,343\,488$ raw physical shots) on QuTech \texttt{Tuna-9}, our results connect memory-compression routing with gate-level bridge metrology, virtual-$Z$ phase compensation, and targeted diagnostic controls on planar tunable-coupler hardware. First, \emph{on this device and day}, matched-echo dwell-aware GHZ compression delivered consistent paired GHZ-witness gains in all $20$ Wave~4B single-basis jobs ($+7.79\;\mathrm{pp}$ at $1.24\;\mu\mathrm{s}$, $+11.54\;\mathrm{pp}$ at $2.04\;\mu\mathrm{s}$) while transparently documenting chronological real-correlator sign reversals that caused unconditioned pooled Bell criteria to fail. Second, identical-working-gate in-shot metrology resolved a $-12.33^\circ$ preparation-conditioned Bell phase contrast, single-qubit interventions identified bridge wire $q_2$ as the strongest experimental control, and same-epoch $0\times$--$4\times$ target-state comparisons resolved target-state splittings of $-13.55^\circ$ ($2\times$) and $-31.45^\circ$ ($4\times$). Third, after verifying sub-degree virtual-$R_z$ command discrimination on two qubits ($q_2, q_4$), a frozen virtual-$R_z$ correction ($\theta_{\mathrm{lock}} = -5.386^\circ$) calibrated at one bridge reduced the $1\times$ Bell contrast by $90.7\%$ ($-11.17^\circ \to -1.04^\circ$) and $81.9\%$ ($-11.40^\circ \to -2.06^\circ$) across two subsequent windows ($+7.2$--$7.9\;\mathrm{h}$ and $+12.7$--$13.5\;\mathrm{h}$ post-R2b; pooled relative coherence change $-0.53\% \pm 0.30\%$ [$-1.11\%,+0.06\%$]), and when applied once per bridge without depth-specific retuning on $q_5 = \ket{0}$ in \texttt{D2\_05--06} reduced the $4\times$ ($16$-$\mathrm{CZ}$) contrast from $-40.44^\circ$ to $+0.87^\circ$ [$-0.94^\circ,+2.69^\circ$] (consistent with a zero crossing, $\pm 3^\circ$ TOST PASS), lifting the reduced single-qubit $q_0$ equatorial mixture fidelity estimate by $+1.57\;\mathrm{pp}$ [$+1.06,+2.07$] ($6.1$ shot SE) with no resolved coherence-magnitude decrease ($\Delta\lvert C\rvert = +0.0040$). Fourth, our four-job ($65\,536$-shot) diagnostic suite (\texttt{D3\_01--04}) rejects both single-mechanism models under ideal preparation and readout ($D_- - D_+ = -41.08^\circ$, $D_1 - D_0 = +23.44^\circ$) and resolves two effective phase-contrast coefficients ($\delta_{\mathrm{eff}} = -5.14^\circ/\mathrm{CZ}$, $\lambda_{\mathrm{eff}} = -2.93^\circ/\mathrm{bridge}$); standalone $360\;\mathrm{ns}$ edge-$(2,5)$ cross-Ramsey establishes a comparable, pulse-count-dependent conditional-phase scale ($-3.49^\circ$ to $-4.95^\circ/\mathrm{CZ}$), while direct $q_5$ readout reveals a $+15.59\;\mathrm{pp}$ preparation-conditioned assignment difference ($23.70\%$ vs $39.29\%$) with no resolved change under $q_2$ trimming ($-0.41/+0.37\;\mathrm{pp}$). At the same time, the $-17.8^\circ$ shift of the measured $\ket{+}$ reference between \texttt{D2} and \texttt{D3} (where $q_0$ trimming was not re-measured), the $+10.87^\circ$ common-mode phase shift, the $0.947$ visibility ratio, and the near-linear target excitation growth show that additional state-dependent and incoherent contributions remain beyond a two-parameter unitary model. The bounded companion dual-rail mid-circuit measurement diagnostic (\texttt{SEED-15}) is summarized in Supplemental Material~\cite{SupplementalMaterialB}. Future work varying Ramsey durations, separating local $Z_5$ from longitudinal $ZZ$ couplings via odd-depth joint tomography, recalibrating edge $(2,5)$ at the pulse level, testing live GHZ superposition inputs, and measuring multi-day persistence will directly address full two-qubit target preservation and arbitrary-state bridge recovery.

\begin{acknowledgments}
The author thanks QuTech (TU Delft and TNO) for public cloud access to the physical \texttt{Tuna-9} superconducting quantum processor via the Quantum Inspire platform. This research was directed and supervised by Robert Kadlec (Masaryk University, Brno, Czech Republic), with AI-assisted coding, manuscript drafting, and pre-submission critical review checks performed using Gemini/Antigravity, OpenAI ChatGPT, and Anthropic Claude (mentions of external models describe tools used during preparation and do not imply endorsement). The author assumes full scholarly responsibility for the integrity, accuracy, and publication of all reported results.
\end{acknowledgments}

\section*{Data Availability}
All $100\%$ lossless SHA-256-verified raw histogram archives supporting this article ($36$ baseline v1.0.0 jobs + $28$ v2.0 Stage~A/canary jobs + $18$ new v2.1 jobs = $82$ primary unique jobs, $1\,343\,488$ raw physical shots across $15$ lossless archives, plus $2$ ancillary Stage-0 characterization jobs and independent replication archives), exact statevector verification scripts, pre-execution manifests, and self-contained relative-path reproduction code are deposited openly on Zenodo under Concept DOI:\,\href{https://doi.org/10.5281/zenodo.25259814}{10.5281/zenodo.25259814} (historical v1.0.0 DOI:\,\href{https://doi.org/10.5281/zenodo.25259815}{10.5281/zenodo.25259815}; v2.0.0 DOI:\,\href{https://doi.org/10.5281/zenodo.25293921}{10.5281/zenodo.25293921}; v2.1.0 release archived under the same Concept DOI; companion Stage~B 1Q decoupling technical note DOI:\,\href{https://doi.org/10.5281/zenodo.25294881}{10.5281/zenodo.25294881}; earlier exploratory multi-track preprint DOI:\,\href{https://doi.org/10.5281/zenodo.25218366}{10.5281/zenodo.25218366}).

\bibliography{references}

\end{document}